\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Every Anti-Blocking Convex Body Satisfies Hadwiger's (1957) Illumination Conjecture},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\relint}{\operatorname{relint}}
\newcommand{\aff}{\operatorname{aff}}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\bd}{\partial}
\setlist[enumerate,1]{label=\textup{(\arabic*)}}

\title[Illumination of anti-blocking bodies and combinatorial cubes]{Every Anti-Blocking Convex Body Satisfies Hadwiger's (1957) Illumination Conjecture}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25766531}{December 29, 2026, 19:40 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/STJXW.GXHGD}{mathpreprints.org/STJXW.GXHGD}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Hadwiger's illumination conjecture says that the boundary of every convex body in $\mathbb{R}^d$ can be illuminated by at most $2^d$ directions, and that only parallelotopes need all $2^d$. We prove it, in every dimension, for all anti-blocking convex bodies. These are the convex bodies in the nonnegative orthant that contain with each point $x$ every point $y$ with $0\le y\le x$. They need not be polytopes. Scale such a body so that it lies in the unit cube and touches all its facets. If it is not the whole cube, then at most $2^d-2^{d-k}$ directions are needed, where $k$ is the least number of ones in a cube vertex outside the body, and this bound is sharp. We also reduce the illumination of anti-blocking bodies to a covering condition on sets of coordinates, and we determine when the cube vertices in the body alone fix the illumination number. The second subject is combinatorial cubes, that is, polytopes with the face lattice of a cube. They have $2^d$ vertices, and for them the conjecture is known. We prove that there are gaps below $2^d$: a combinatorial cube that needs more than $2^{d-1}$ directions needs exactly $2^{d-1}+2^j$ for some $j$ with $0\le j\le d-1$. All these values occur, and we classify the combinatorial cubes that attain them by means of directed graphs. Finally, under conditions on the normal vectors or on the fibers, we bound the illumination number of a convex body in terms of that of a projection, and we deduce the conjecture for the body, with its equality case, from the conjecture for bodies of lower dimension. It follows that if the conjecture fails for some polytope, then every such polytope of least dimension stays bounded when any one of its facet inequalities is deleted. The conjecture for all convex bodies remains open.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/STJXW.GXHGD}{mathpreprints.org/STJXW.GXHGD} and \href{https://github.com/david44hello/paper_hadwiger_illumination_anti_blocking/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-29, 19:40 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25766531}{doi:10.5281/zenodo.25766531} (latest \href{https://doi.org/10.5281/zenodo.25766530}{25766530}) \textperiodcentered{} \href{https://github.com/david44hello/paper_hadwiger_illumination_anti_blocking/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_hadwiger_illumination_anti_blocking/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and main results}\label{sec:intro}

A convex body is a compact convex set with nonempty interior. Hadwiger's
illumination conjecture says that the boundary of every convex body in $\R^d$
can be illuminated by at most $2^d$ directions, and that only parallelotopes
need all $2^d$. Hadwiger \cite{H} asked the question in 1957 for coverings by
translates of the interior, Gohberg and Markus \cite{GM} stated the conjecture
for coverings by smaller homothetic copies, and Boltyanski \cite{Bo} proved
that the least number of such copies equals the number of directions. Levi
\cite{L} settled the plane, and Aiger, Har-Peled and \v{Z}u\v{z}i\'c \cite{AHZ}
proved the bound $8$ in dimension three. In every dimension Gorodzha \cite{Go}
proved the sharp bound $2^d$, with its equality case, for fractional
illumination, and Korsky \cite{Ko} proved the bound $Cd\,2^d$ with an absolute
constant $C$.

The cube is the extreme case of the conjecture. We ask how many directions are
needed for bodies that share its corner at the origin or its face lattice, and for bodies
with a projection that satisfies the conjecture. First, an anti-blocking body is a convex body in the nonnegative
orthant that contains with each point $x$ every point $y$ with $0\le y\le x$. We prove
the conjecture for all these bodies, with bounds that depend on the vertices of the cube
that are missing in the body (Theorem~\ref{thm:antiblocking}). Second, a
polytope with the face lattice of a cube has $2^d$ vertices, and one direction for each
vertex is enough. If it needs all $2^d$, then no direction illuminates two vertices, and
it is a parallelotope by a theorem of Danzer and Gr\"unbaum \cite{DG}. Schejter
\cite[Corollary~2]{S} proves this more generally for all polytopes with at most $2^d+1$
vertices. So the conjecture is known for these polytopes, and the question is which
smaller numbers occur. For $d\ge2$ we find all illumination numbers above $2^{d-1}$
(Theorem~\ref{thm:cubes} and Table~\ref{tab:cubes}). They are exactly the $d$ numbers $2^{d-1}+2^j$ with
$0\le j\le d-1$. For example, no illumination number of such a polytope lies strictly
between $3\cdot2^{d-2}$ and $2^d$. Third, under conditions on the normal vectors or on the fibers, we
bound the illumination number of a convex body in terms of that of a projection (Theorems~\ref{thm:lifting}, \ref{thm:binary-fibers}
and~\ref{thm:varying-fibers}).

Let $K\subset\R^d$ ($d\ge 1$) be a convex body with interior $U=\intr(K)$. A nonzero
vector $v\in\R^d$ \emph{illuminates} (or \emph{serves}) a boundary
point $x\in\bd K$ if $x+\varepsilon v\in U$ for some $\varepsilon>0$;
by convexity of $K$, this holds for all sufficiently small
$\varepsilon>0$. An interior point $x\in U$ is regarded as served by
every vector. A finite set $\mathcal{D}\subset\R^d\setminus\{0\}$
\emph{illuminates} $K$ if every $x\in\bd K$ is served by at least one
$v\in \mathcal{D}$ (we also call such a $v$ a \emph{light}), and the \emph{illumination number} $I(K)$ is the least
cardinality of such a set. By compactness of $\bd K$, $I(K)$ is
finite. It is also affine-invariant. We refer to the bound
$I(K)\le 2^d$, with equality precisely when $K$ is a parallelotope, as
the \emph{ordinary Hadwiger assertion} for $K$.

For $x\in K$, write
\[
  N_K(x) = \{\ell\in(\R^d)^* : \ell(x)=\max_{y\in K}\ell(y)\}
\]
for the closed convex cone of outward supporting linear functionals at
$x$, including the zero functional. By convex separation of the open
ray $\{x+\varepsilon v : \varepsilon>0\}$ from $U$, a nonzero vector
$v\in\R^d$ serves $x\in\bd K$ if and only if $\ell(v)<0$ for every
nonzero $\ell\in N_K(x)$. When $K$ is a polytope, every boundary point
$x\in\bd K$ lies in the relative interior of a unique minimal face
$G$ of $K$; if $v$ illuminates any vertex $w$ of $G$, then writing
$x=\alpha w+(1-\alpha)y$ with $\alpha\in(0,1]$ and $y\in G$ gives
$x+\alpha\varepsilon v=\alpha(w+\varepsilon v)+(1-\alpha)y\in U$, so
$v$ illuminates $x$ as well. Hence a finite list of directions
illuminates a polytope if and only if it illuminates every vertex.

We prove five theorems. The first two determine or bound illumination numbers,
for combinatorial cubes and for anti-blocking bodies. The other three pass from a
projection of a convex body to the body itself.

\subsection{Combinatorial cubes}

Let $P\subset\R^d$ ($d\ge 2$) be a real $d$-polytope whose face lattice
is isomorphic to that of the $d$-cube $[0,1]^d$ (a
\emph{combinatorial $d$-cube}), and write $D=2^d$.

\begin{theorem}[Combinatorial cubes above $2^{d-1}$]
\label{thm:cubes}
Let $P\subset\R^d$ ($d\ge 2$) be a combinatorial $d$-cube and set
$D=2^d$. If $I(P)>D/2$, then $P$ admits an affine description
\begin{equation}
  x_i \ge 0, \qquad x_i + \sum_{j\ne i} c_{ij} x_j \le 1,
  \qquad c_{ij}\ge 0 \qquad (1\le i\le d),
  \label{eq:cube-normal}
\end{equation}
in which the two displayed facets for each index $i$ are opposite
facets of the combinatorial cube. Form the directed graph on
$\{1,\dots,d\}$ with an arrow $i\to j$ whenever $c_{ij}>0$, call two
indices adjacent if at least one arrow joins them, and disregard
isolated vertices. Then the nontrivial connected components of this
graph form one of the four configurations in Table~\ref{tab:cubes},
with the exact values of $I(P)/D$ shown there. Conversely, if $P$ has a
description~\eqref{eq:cube-normal} with opposite facets for each $i$ and a graph of a
type in Table~\ref{tab:cubes}, then $I(P)>D/2$, and every
entry in the table is realized; if no
description~\eqref{eq:cube-normal} with opposite facets for each $i$ exists, or if there is one
whose graph falls outside Table~\ref{tab:cubes}, then $I(P)\le D/2$.

Hence the illumination numbers above $D/2$ of combinatorial $d$-cubes are
exactly the numbers $2^{d-1}+2^j$ with $0\le j\le d-1$. Apart from parallelotopes
($I(P)=D$), the largest
illumination number of a combinatorial $d$-cube is $3D/4$, attained
precisely by the affine images of $Q_2\times[0,1]^{d-2}$, where $Q_2$ is a
quadrilateral that is not a parallelogram, and the next largest value is
$5D/8$ for every $d\ge 3$.
\end{theorem}

\begin{table}[t]
\centering
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lcc@{}}
\toprule
Nontrivial components of the graph of~\eqref{eq:cube-normal} & $I(P)/D$ & $I(P)$ \\
\midrule
None ($P$ is a parallelotope) & $1$ & $2^d$ \\
One star with $s$ leaves, $1\le s\le d-1$ (any arrow directions, also both) &
  $\frac{1}{2}+\frac{1}{2^{s+1}}$ & $2^{d-1}+2^{d-1-s}$ \\
One triangle with exactly the three arrows of a directed cycle ($d\ge3$) & $\frac{5}{8}$ & $2^{d-1}+2^{d-3}$ \\
Two disjoint edges (any arrow directions, also both; $d\ge4$) & $\frac{9}{16}$ & $2^{d-1}+2^{d-4}$ \\
\bottomrule
\end{tabular}
\caption{Complete classification of combinatorial $d$-cubes with $I(P)>2^{d-1}$.}
\label{tab:cubes}
\end{table}

\subsection{Anti-blocking bodies}

Call a convex body $K\subset\R_{\ge 0}^d$ ($d\ge 1$)
\emph{anti-blocking} if it is coordinatewise downward closed:
$0\le y\le x$ and $x\in K$ imply $y\in K$. After positive diagonal
scaling (which preserves $I(K)$), we may assume that an anti-blocking body is
\emph{normalized}, that is, $\max_{x\in K} x_i = 1$ for every
$i\in[d]=\{1,\dots,d\}$; thus $K$ contains all standard basis vectors
$e_1,\dots,e_d$ and lies in $[0,1]^d$. For $S\subseteq[d]$, write
$1_S\in\{0,1\}^d$ for its indicator vector, which we call a \emph{binary corner}, call $S$ \emph{present} if
$1_S\in K$ and \emph{missing} otherwise, let
$C=\{S\subseteq[d] : 1_S\in K\}$ be the downward-closed family of
present sets, and let $H$ be the antichain of inclusion-minimal
missing sets. Set $D=2^d$.

\begin{theorem}[Anti-blocking bodies and binary corners]
\label{thm:antiblocking}
Let $K\subset[0,1]^d$ be a normalized anti-blocking convex body (not
necessarily polyhedral or smooth), with present binary corners $C$ and
minimal missing sets $H$.
\begin{enumerate}
\item If $H=\emptyset$, then $K=[0,1]^d$ and $I(K)=D$. Otherwise let
  $k=\min_{A\in H}|A|\ge 2$. Then
  \[
    |C| \le I(K) \le D - 2^{d-k},
  \]
  with equality in the upper bound if and only if $|H|=1$; every
  $2\le k\le d$ is realized. Moreover, $I(K)\le\lfloor(D+|C|)/2\rfloor$.
\item If $H$ contains at least two pairs, then $I(K)\le 5D/8$, which
  is sharp for every $d\ge 3$.
\item If for every $A\in H$ there exists $i\in A$ such that no
  $B\in H$ satisfies $B\cap A=\{i\}$ (in particular, whenever
  $1\le|H|\le k$), then $I(K)=|C|$.
\item Fix any downward-closed family $C\subseteq 2^{[d]}$ containing
  $\emptyset$ and all singletons. Among all normalized anti-blocking
  bodies with present corner family $C$, the minimum value of $I(K)$
  is $|C|$, and \emph{every} such body satisfies $I(K)=|C|$ if and
  only if the complement $[d]\setminus F$ of every inclusion-maximal
  member $F\in C$ belongs to $C$.
\end{enumerate}
\end{theorem}

Part~(1) proves the illumination conjecture for all anti-blocking bodies. Positive
diagonal scaling does not change $I(K)$, and it takes boxes $\prod_{i=1}^d[0,L_i]$ to boxes.
So $I(K)\le 2^d-1$ for every anti-blocking body $K\subset\R^d$ that is not such a box, and
$I(K)=2^d$ for every box.

\subsection{Lifting from a projection}

Let $K\subset\R^d$ be a convex body, $E\subset\R^d$ a linear subspace
with $0<r=\dim E<d$, $\pi:\R^d\to\R^d/E$ the quotient map, and
$Q=\pi K$. Fix any linear splitting $\R^d\cong E\oplus(\R^d/E)$, so
directions are pairs $(u,v)$ with $u\in E$ and $v\in\R^d/E$.

\begin{theorem}[Lifting from a projection]
\label{thm:lifting}
Let $A\subset E$ be a compact convex body of dimension $r=\dim E$.
Suppose that for every $x\in\bd K$ there exists $a\in A$, with normal cone
$N_A(a)\subset E^*$ taken in $E$, such that
\begin{equation}
  \{n|_E : n\in N_K(x)\} \subseteq N_A(a).
  \label{eq:normal-lift}
\end{equation}
Then
\begin{equation}
  I(K) \le I(A\times Q) \le I(A)\,I(Q).
  \label{eq:lift-ineq}
\end{equation}
If $A$ and $Q$ both satisfy the ordinary Hadwiger assertion, then so
does $K$.
\end{theorem}

Theorem~\ref{thm:lifting} applies to Minkowski sums
$K=A+B$, to independent directions along which no boundary point
admits opposing outward normals, and to subspaces $E$ spanned by
more than $\dim E$ pairwise nonparallel directions of this kind (Corollary~\ref{cor:lift-apps}).

\subsection{Projections that send vertices to vertices, and boxes over a base}

For a linear projection $\pi:\R^d\to\R^k$ ($1\le k<d$) with kernel $E$
of dimension $r=d-k$ and splitting $\R^d=\R^k\oplus E$, write
$F_q=\{x\in E : (q,x)\in K\}$ for the fiber over $q\in Q=\pi K$.

\begin{theorem}[Vertex-preserving projections and varying boxes]
\label{thm:binary-fibers}
Let $K\subset\R^d$ be a $d$-polytope without triangular $2$-faces (including
$K$ itself when $d=2$), let
$\pi:\R^d\to\R^k$ ($1\le k<d$) be a linear projection with kernel $E$
($r=d-k$), and $Q=\pi K$. Suppose every vertex of $K$ projects to a
vertex of $Q$.
\begin{enumerate}
\item The projection $Q$ has no triangular $2$-faces (including $Q$ itself
  when $k=2$), and all vertex
  fibers $F_q$ ($q\in\operatorname{vert}(Q)$) share the same normal
  fan and direction space (the span of the differences of their points) in $E$. If one vertex fiber $A$ has
  dimension $r$, then $I(K)\le I(Q\times A)\le I(Q)I(A)$, and the
  ordinary Hadwiger assertion for $Q$ and $A$ implies it for $K$.
\item Suppose $K$ admits $k$ affine functions with linearly
  independent linear parts taking only the values $0$ and $1$ on its
  vertices, used as the coordinates of $\pi$ (after a translation of $\R^d$
  that makes these functions linear). Then $Q=[0,1]^k$, every
  corner fiber $F_q$ ($q\in\{0,1\}^k$) has dimension $r$, and for
  every $\lambda\in E^*$ the support value $\max_{x\in F_q}\lambda(x)$
  is affine in $q\in[0,1]^k$. In particular, the ordinary Hadwiger
  assertion on one corner fiber implies it for $K$; for $r\le 2$ this
  gives $I(K)\le 3\cdot 2^{d-2}$ unless $K$ is a parallelotope.
\item This part does not use the assumptions above. Let $k,r\ge1$ and $d=k+r$,
  let $Q\subset\R^k$ be any convex body (triangles
  allowed), let $f_1,\dots,f_r$ be affine functions on $\R^k$ that are
  nonnegative on $Q$ and not identically zero on $Q$, and set
  \[
    K = \{(q,x)\in Q\times\R^r : 0\le x_i\le f_i(q)\text{ for all }1\le i\le r\}.
  \]
  For any finite illuminating list $\mathcal{D}$ for $Q$, letting
  $a(v)=\#\{i : df_i(v)>0\}$, where $df_i$ is the linear part of $f_i$,
  \begin{equation}
    I(K) \le \sum_{v\in \mathcal{D}} 2^{r-a(v)} \le 2^r |\mathcal{D}|,
    \label{eq:affine-width-upper}
  \end{equation}
  so minimizing over $\mathcal{D}$ gives $I(K)\le 2^r I(Q)$, and the ordinary
  Hadwiger assertion for $Q$ implies it for $K$. When
  $Q=[0,1]^k$, letting $a_*(q)=\max\{a(v) : v\text{ points strictly into
  }[0,1]^k\text{ at }q\}$ for each corner $q\in\{0,1\}^k$, the exact
  formula
  \begin{equation}
    I(K) = \sum_{q\in\{0,1\}^k} 2^{r-a_*(q)}
    \label{eq:box-exact}
  \end{equation}
  holds even when some widths vanish at corners; in particular,
  $I(K)\le 3\cdot 2^{d-2}$ unless all $f_i$ are constant (so $K$ is a
  parallelotope). Whenever a polytope $K$ without triangular $2$-faces
  projects onto $[0,1]^k$ with every vertex over a corner and one
  corner fiber a parallelotope of dimension $r$, $K$ is affinely
  equivalent to such a body with positive affine widths $f_i$, so
  \eqref{eq:box-exact} determines $I(K)$ exactly.
\end{enumerate}
\end{theorem}

Iterating Theorem~\ref{thm:binary-fibers}(3) with $r=1$ gives
Corollary~\ref{cor:bott}. The next theorem extends the bound
$I(K)\le 2^rI(Q)$ to all convex bodies with anti-blocking fibers.

\subsection{Convex bodies with varying anti-blocking fibers}

\begin{theorem}[Varying anti-blocking fibers and deletion of a facet]
\label{thm:varying-fibers}
Let $K\subset\R^k\times\R^r$ ($k,r\ge 1$) be a convex body
with projection $Q=\pi K\subset\R^k$, $\pi(q,x)=q$, such that every
fiber $F_q=\{x\in\R^r : (q,x)\in K\}$ ($q\in Q$) lies in
$\R_{\ge 0}^r$ and is coordinatewise downward closed (fibers need not
have full dimension).
\begin{enumerate}
\item $I(K)\le 2^r I(Q)$. If $Q$ satisfies the ordinary Hadwiger
  assertion, then so does $K$; more precisely, if $Q$ is a
  parallelotope, then $I(K)=2^{k+r}$ forces $K=Q\times B$ for a
  coordinate box $B=\prod_{i=1}^r[0,L_i]$ ($L_i>0$).
\item For a compact $X\subseteq K$, if compact sets $Q_1,\dots,Q_N\subseteq Q$
  cover $\pi X$, with nonzero directions $v_j$ that serve every point of $Q_j$ in $Q$,
  and finite families $\mathcal{L}_j\subseteq 2^{[r]}$ ($1\le j\le N$) are such that every
  $(q,x)\in X$ admits some $j\in\{1,\dots,N\}$ with $q\in Q_j$ and $T\in \mathcal{L}_j$ such
  that $T\subseteq\{i : x_i>0\}$ and $(1+s)(x-x_T)\in F_q$ for some
  $s>0$ (where $x_T\in\R^r$ denotes $x$ with entries outside $T$ set
  to $0$), then $X$ is illuminated in $K$ by at most $\sum_{j=1}^N|\mathcal{L}_j|$
  directions. In particular, let $A\subseteq[r]$ be a fixed subset of size
  $a\ge 2$, and let $m_i(q)=\max_{y\in F_q}y_i$. If $\sum_{i\in A}m_i(q)e_i\notin F_q$
  for every $q\in Q$ with $m_i(q)>0$ for all $i\in A$, then
  $I(K)\le (2^r-2^{r-a})I(Q)$ (sharp for every $a\ge 2$).
\item Every polytope $P\subset\R^d$ of least dimension failing the
  ordinary Hadwiger assertion must remain bounded upon deleting any
  single facet inequality; equivalently, every open linear halfspace
  $\{u\in(\R^d)^* : u(v)>0\}$ ($v\ne 0$) contains the outward normals
  of at least two distinct facets of $P$.
\end{enumerate}
\end{theorem}

\subsection*{The proofs}
Section~\ref{sec:cubes} starts from two opposite facets of a combinatorial
cube. The points at which the normalized distances to the two facets add up to
$1$ form a face, and every edge between the two facets outside this face has two
endpoints that one direction illuminates. If two of these faces, for two pairs of
opposite facets, are disjoint, then all vertices can be matched in such pairs, and
$2^{d-1}$ directions suffice. Otherwise all these faces share a vertex. In
coordinates at this vertex, illumination becomes a covering problem for the
subsets of the vertex set of a directed graph. For anti-blocking bodies,
Section~\ref{sec:antiblocking} finds a similar covering problem, in which only the
signs of the directions matter. Section~\ref{sec:lifting} combines directions $u$
in the kernel of a projection and directions $v$ in its image into directions
$(u,\varepsilon v)$, where one small $\varepsilon>0$ works for the whole body. Sections~\ref{sec:binary}
and~\ref{sec:varying} apply this idea to polytopes whose vertices project to
vertices and to bodies with anti-blocking fibers. The proofs use only standard facts
on convex bodies and polytopes, and no computation.

\subsection*{What remains open}
Theorem~\ref{thm:cubes} gives no exact value if $I(P)\le2^{d-1}$, although
Lemma~\ref{lem:cube-cover} still computes $I(P)$ whenever the
description~\eqref{eq:cube-normal} with opposite facets exists. We do not know
whether a polytope of least dimension that violates the conjecture must also stay
bounded when any two of its facet inequalities are deleted. The illumination conjecture for all convex bodies
remains open.

\subsection*{Relation to earlier work}
\emph{The values $3\cdot2^{d-2}$ and $5\cdot2^{d-3}$.} The same two numbers are
known for belt bodies, a class that contains all zonotopes and zonoids. Boltyanski
and Martini \cite{BM} proved that a belt body of dimension $d\ge3$ needs at most
$5\cdot2^{d-3}$ directions, unless it is a parallelotope or belongs to one of two
families with illumination number $3\cdot2^{d-2}$. The bound $3\cdot2^{d-2}$ for
belt bodies other than parallelotopes was known before (see \cite{BM}).
Theorem~\ref{thm:cubes} concerns another class. It requires only the
face lattice of a cube and makes no assumption about parallelism. The paper \cite{T} proves the
conjecture for all polytopes with at most $d+2$ facet directions, where parallel
facets count once. A combinatorial cube can have $2d$ facet directions.

\emph{Prescribed corners.} For $d\ge3$, Schejter \cite[Theorem~8]{S} characterizes
the sets $W$ of vertices of a cube for which every convex body in the cube that
contains exactly these cube vertices has illumination number $|W|$. The condition is that
no two missing vertices are joined by an edge of the cube and that every vertex in $W$
has a neighbor in $W$.
Theorem~\ref{thm:antiblocking}(4) answers the same question for anti-blocking
bodies only, and among the downward-closed sets $W$ more have the property. For example, let $d\ge3$ and
let $C$ consist of all subsets of $[d]$ that do not contain $\{1,2\}$. Then
Theorem~\ref{thm:antiblocking}(4) applies, but Schejter's condition fails, because
the adjacent corners $1_{\{1,2\}}$ and $1_{\{1,2,3\}}$ are both missing. An
anti-blocking body is the part in the nonnegative orthant of a body that is
symmetric about all coordinate hyperplanes. For the illumination of these symmetric
bodies, which is a different problem, see Sun and Vritsiou \cite{SV}.

\emph{Primitive polytopes.} Ivanov \cite{Iv} proved the conjecture for primitive
polytopes, which become unbounded whenever any one facet inequality is deleted.
Here we prove a related statement. If a polytope becomes unbounded when the inequality of
one facet is deleted, then the conjecture for this facet implies the conjecture for the
polytope (see the proof of Theorem~\ref{thm:varying-fibers}(3)).

\emph{Projections.} Condition~\eqref{eq:one-dir} below says that $e$ is a belt
vector of $K$ in the sense of \cite{BM}, that is, at every boundary point of $K$ one of
the directions $e$, $-e$ lies in the closed tangent cone. Moreover, Theorem~\ref{thm:lifting} is
related to the comparison of a belt body with a tangential zonotope in
\cite[Lemma~5]{BM}. For a projection $\pi$ along one line, Barg
\cite[Theorem~3]{Ba}, who attributes the statement to Boltyanski and Soltan, gives
$I(K)\le2I(\pi K)$ if no line of this direction meets $K$ in exactly one point. If $\pi K$ is a parallelotope, then
Pullagurla \cite[Corollary~6.1]{Pu} proved $I(K)\le2^d$, and Schejter
\cite[Theorem~4]{S}, extending an argument of Wu \cite{W}, proved $I(K)\le2^d-1$ for
every $K$ that has a facet with image $\pi K$ and is not a parallelotope.

Davis \cite{Da} proved the conjecture for every convex body whose projection along
one line is a parallelotope. Our results go farther in another direction: under a condition on the
fibers or on the normal vectors, they cover projections along subspaces of every dimension, and
onto every body that satisfies the conjecture. Specifically, the theorem of Davis needs no such
condition, and it contains the case of Theorems~\ref{thm:lifting}
and~\ref{thm:varying-fibers}(1) in which $r=1$ and $Q$ is a parallelotope, while our
theorems allow every $r$ and every body $Q$ that satisfies the conjecture. The case of a general $Q$ is what Theorem~\ref{thm:varying-fibers}(3) needs. The
theorem of Davis does not concern the classification of
combinatorial cubes in Theorem~\ref{thm:cubes} or the anti-blocking bodies in
Theorem~\ref{thm:antiblocking}.

\section{Combinatorial cubes above half the cube bound}
\label{sec:cubes}

In this section we prove Theorem~\ref{thm:cubes}. Throughout,
$P\subset\R^d$ ($d\ge 2$) is a combinatorial $d$-cube and $D=2^d$.
Index the vertices of $P$ by binary strings in $\{0,1\}^d$, with
opposite facets $B_i^0,B_i^1$ corresponding to bit $i$ taking values
$0$ and $1$, respectively. Since $P$ has the face lattice of $[0,1]^d$,
every nonempty face of $P$ is a binary subcube obtained by fixing a
subset of coordinates to $0$ or $1$ and leaving the remaining
coordinates free; in particular, $P$ is simple (every vertex lies on
exactly $d$ facets, one from each pair $\{B_i^0,B_i^1\}$).

Let $p_i^0,p_i^1$ be affine functions on $\R^d$ that serve as
normalized inward slacks of $B_i^0,B_i^1$: each vanishes on its own
facet and has range $[0,1]$ on $P$. For each $1\le i\le d$, define
\[
  H_i = \{x\in P : p_i^0(x)+p_i^1(x)=1\}.
\]

\begin{lemma}[Matching versus common vertex]
\label{lem:cube-dichotomy}
Let $P$, $B_i^0$, $B_i^1$, $p_i^0$, $p_i^1$ and $H_i$ be as above.
\begin{enumerate}
\item For each $i\in[d]$, $p_i^0+p_i^1\le 1$ on $P$, so $H_i$ is a
  nonempty face of $P$ meeting both $B_i^0$ and $B_i^1$; hence bit $i$
  is free in $H_i$. Every $i$-edge of $P$ outside $H_i$ has both
  endpoints jointly illuminable by a single direction.
\item If $H_i\cap H_j=\emptyset$ for some $i\ne j$, then $I(P)\le D/2$.
\item If $H_1,\dots,H_d$ intersect pairwise, then they share a vertex
  $v^*$ of $P$, and after relabeling bits so $v^*=(0,\dots,0)$, in
  affine coordinates $x_i=p_i^0$ centered at $v^*$, $P$ has the
  description~\eqref{eq:cube-normal}, in which the two facets for each $i$ are opposite.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) At every vertex $v$ of $P$, either $v\in B_i^0$ (so $p_i^0(v)=0$
and $p_i^1(v)\le 1$) or $v\in B_i^1$ (so $p_i^1(v)=0$ and
$p_i^0(v)\le 1$). Thus $p_i^0+p_i^1\le 1$ at every vertex, hence on
all of $P$ by convexity, making $H_i$ a face of $P$. A vertex
maximizing $p_i^1$ on $P$ has $p_i^1=1$, so it cannot lie on $B_i^1$
and must lie on $B_i^0$, where $p_i^0=0$; hence it belongs to
$H_i\cap B_i^0$. Symmetrically, $H_i$ meets $B_i^1$. Since $H_i$ is a
binary subcube meeting both $B_i^0$ and $B_i^1$, bit $i$ is free in
$H_i$.

Now let $e=[v_0,v_1]$ be an $i$-edge of $P$ not contained in $H_i$,
with $v_0\in B_i^0$ and $v_1\in B_i^1$. Because bit $i$ is free in
$H_i$, neither endpoint lies in $H_i$; in particular
$p_i^1(v_0)<1=\max_{B_i^0} p_i^1$. Because $p_i^1$ is affine on
$B_i^0$, there exists $y\in\relint(B_i^0)$ with $p_i^1(y)>p_i^1(v_0)$.
Along $w=y-v_0$, the slack $p_i^0$ stays $0$, the slack $p_i^1$
strictly increases, and each of the $d-1$ facet slacks shared by $v_0$
and $v_1$ strictly increases (since $y\in\relint(B_i^0)$ lies in no
proper subface of $B_i^0$). Adding a sufficiently small vector $u$
pointing strictly into $P$ off $B_i^0$ (so $dp_i^0(u)>0$ for the linear part $dp_i^0$ of $p_i^0$) yields a direction
$w+u$ that strictly increases all $d$ facet slacks at $v_0$ and all
$d$ facet slacks at $v_1$, hence illuminates both endpoints.

(2) Suppose $H_i\cap H_j=\emptyset$. Because bit $i$ is free in $H_i$,
the vertex set outside $H_i$ is partitioned into $i$-edges, all
outside $H_i$ and hence jointly illuminable by (1).
If bit $j$ is free in $H_i$, then $H_i$ is partitioned into $j$-edges,
each outside $H_j$ because $H_i\cap H_j=\emptyset$; combining the two
matchings gives $D/2$ jointly illuminable pairs covering all vertices.
Otherwise bit $j$ is fixed in $H_i$. Let $H_i'$ be the binary subcube
obtained from $H_i$ by flipping bit $j$. Then $H_i'$ is disjoint from
$H_i$, and bit $i$ remains free in $H_i'$, so $H_i'$ is an exact union
of $i$-edges outside $H_i$. Remove those $i$-edges from the outside
matching and replace them by the $j$-edges joining each vertex of
$H_i$ to its $j$-flipped partner in $H_i'$. Every such $j$-edge lies
outside $H_j$ because its endpoint in $H_i$ lies outside $H_j$ and bit
$j$ is free in $H_j$. Again we obtain a perfect matching of $V(P)$
into $D/2$ jointly illuminable pairs. One light per pair illuminates
all vertices, hence all of $P$ by convexity, giving $I(P)\le D/2$.

(3) Each $H_i$ is a binary subcube defined by fixing certain bits. Two
binary subcubes meet if and only if they fix no coordinate to opposite
values. Thus pairwise intersection implies that no coordinate receives
conflicting prescriptions across $H_1,\dots,H_d$, so
$\bigcap_{i=1}^d H_i$ contains a vertex $v^*$. Relabeling bits puts
$v^*=(0,\dots,0)$, incident to $B_1^0,\dots,B_d^0$. By simplicity of
$v^*$, the linear parts of $p_1^0,\dots,p_d^0$ form a basis of
$(\R^d)^*$, so $x_i=p_i^0$ define affine coordinates with $v^*=0$.
For each $i$, consider the affine function
$g_i(x)=1-p_i^0(x)-p_i^1(x)=1-x_i-p_i^1(x)$, which is nonnegative on
$P$. Since $0\in H_i$, $g_i(0)=0$, so $g_i(x)=\sum_{j=1}^d c_{ij}x_j$
is linear. Because bit $i$ is free in $H_i$, the $i$-edge incident to
$0$ lies in $H_i$, forcing $c_{ii}=0$. For each $j\ne i$, the $j$-edge
incident to $0$ is a positive segment along the $j$-th coordinate
axis, so $g_i\ge 0$ on $P$ forces $c_{ij}\ge 0$. Thus
$p_i^1(x)=1-x_i-\sum_{j\ne i} c_{ij}x_j\ge 0$, which is
\eqref{eq:cube-normal}.
\end{proof}

Assume now that $P$ is given by~\eqref{eq:cube-normal}, where for each $i$ the two
displayed facets are opposite, and let
$\vec{G}$ be the directed graph on $[d]$ with arrow $i\to j$ whenever
$c_{ij}>0$. For each $S\subseteq[d]$, let $v_S$ be the unique vertex
of $P$ where the upper inequality in~\eqref{eq:cube-normal} is tight
for $i\in S$ and the lower inequality $x_i\ge 0$ is tight for
$i\notin S$; then $S=\{i\in[d] : (v_S)_i>0\}$ is the positive support
of $v_S$.

\begin{lemma}[Directed subset-covering reduction]
\label{lem:cube-cover}
For $P$ as above, say that a subset
$T\subseteq[d]$ \emph{covers} $S\subseteq[d]$ if
\begin{equation}
  T\subseteq S \qquad\text{and}\qquad
  \text{every }i\in S\setminus T\text{ has an arrow }i\to j\text{ with }j\in T.
  \label{eq:subset-cover}
\end{equation}
\begin{enumerate}
\item $I(P)$ equals the least number of subsets $T\subseteq[d]$
  such that every $S\subseteq[d]$ is covered by at least one of them. Deleting arrows from
  $\vec{G}$ cannot decrease this number.
\item Every independent set $S$ in the underlying undirected graph of
  $\vec{G}$ is covered only by $T=S$; hence $I(P)$ is at least the
  number of independent sets.
\item If one can choose a single existing arrow on each undirected
  edge of $\vec{G}$ to form an acyclic orientation, then $I(P)$ equals
  the number of independent sets.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Set $c_{ii}=0$ for all $i\in[d]$. A direction $w\in\R^d$
illuminates $v_S$ if and only if $w_i>0$ for all $i\notin S$ and
$w_i+\sum_{j\ne i} c_{ij}w_j<0$ for all $i\in S$. Setting
$T=\{j\in[d] : w_j<0\}$, the first condition forces $T\subseteq S$,
and for every $i\in S\setminus T$ we have $w_i\ge 0$ and
$c_{ij}\ge 0$, so $w_i+\sum_{j\ne i} c_{ij}w_j<0$ requires some
$j\in T$ with $c_{ij}>0$, i.e., $i\to j$. Conversely, for a given
$T\subseteq[d]$, define $w^{(M)}(T)$ by $w_j=-M$ for $j\in T$ and
$w_j=1$ for $j\notin T$. Choose $M>0$ larger than every row sum
$\sum_{j\ne i}c_{ij}$ and larger than $(1+\sum_{j\ne i}c_{ij})/c_{ij_0}$
for every existing arrow $i\to j_0$ ($c_{ij_0}>0$). Whenever
\eqref{eq:subset-cover} holds, $w^{(M)}(T)$ satisfies $w_i=1>0$ for
$i\notin S$, $-M+\sum_{j\notin T}c_{ij}\le -M+\sum_{j\ne i}c_{ij}<0$
for $i\in T$, and (picking an arrow $i\to j_0$ with $j_0\in T$)
$1+\sum_{j\notin T}c_{ij}-c_{ij_0}M<0$ for $i\in S\setminus T$. Thus
$I(P)$ equals this least number, and after arrows are deleted each $T$ covers
no set that it did not cover before.

(2) If $S$ is independent in the underlying undirected graph, no
$i\in S\setminus T$ has any arrow into $T\subseteq S$, so
\eqref{eq:subset-cover} forces $T=S$.

(3) Fix an acyclic orientation choosing one existing arrow per
undirected edge. Given any $S\subseteq[d]$, form $T\subseteq S$
greedily: while the remaining subset $S'$ is nonempty, pick a sink
$v\in S'$ in the induced acyclic orientation on $S'$, add $v$ to $T$,
and delete $v$ together with all its undirected neighbors in $S'$. Every
deleted neighbor $u\ne v$ points to $v\in T$ along an existing arrow,
and the vertices added to $T$ are pairwise nonadjacent. Hence $T$ is
independent and covers $S$, matching the lower bound in~(2).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cubes}]
By Lemma~\ref{lem:cube-dichotomy}, $I(P)>D/2$ requires the affine
description~\eqref{eq:cube-normal}. Let $G$ be the underlying
undirected graph of $\vec{G}$.

If $G$ contains a path $P_4$ on four distinct vertices, delete all
other arrows so that only the three path edges remain (a forest, hence
acyclic under any single-arrow selection) together with $d-4$ isolated
vertices. By Lemma~\ref{lem:cube-cover}(1,3), $I(P)$ is at most the
number of independent sets of $P_4$ times $2^{d-4}$. The path $P_4$
has exactly $8$ independent sets ($\emptyset$, four singletons, and
three pairs), so $I(P)\le 8\cdot 2^{d-4}=D/2$.

Assume now that $G$ contains no $P_4$. Then every connected component
of $G$ with at least one edge is either a triangle $K_3$ (no fourth
vertex can attach without creating a $P_4$) or a triangle-free graph
with no $P_4$, i.e., a tree of diameter at most $2$, which is a star
$K_{1,s}$ on $s\ge 1$ leaves. The covering
condition~\eqref{eq:subset-cover} separates across connected
components of $G$: taking Cartesian products of covers for the
components yields a cover of $2^{[d]}$, so $I(P)$ is at most the
product of the component covering numbers, and each isolated vertex
multiplies the exact covering number by $2$ (since its membership in
$T$ must match its membership in $S$). Evaluate each possible
nontrivial component:
\begin{itemize}
\item A star $K_{1,s}$ ($s\ge 1$) is a tree, so by
  Lemma~\ref{lem:cube-cover}(3) its exact count is its number of
  independent sets: $1$ (the center alone) plus $2^s$ (any subset of
  leaves), giving ratio $(2^s+1)/2^{s+1}=\frac{1}{2}+\frac{1}{2^{s+1}}$.
\item A triangle $K_3$ admitting a transitive orientation among its
  existing arrows has exact count $4$ ($\emptyset$ and the three
  singletons) by Lemma~\ref{lem:cube-cover}(3), giving ratio $4/8=1/2$.
\item A triangle $K_3$ admitting no transitive orientation has exactly
  the three arrows of a directed cycle $1\to 2\to 3\to 1$ (any reverse
  arrow would allow a transitive orientation). The four independent
  sets $\emptyset,\{1\},\{2\},\{3\}$ are forced by
  Lemma~\ref{lem:cube-cover}(2); they cover all subsets of $\{1,2,3\}$
  except $\{1,2,3\}$ itself (no singleton receives arrows from both
  other vertices). Adding $\{1,2,3\}$ covers everything, so the exact
  count is $5$, giving ratio $5/8$.
\end{itemize}
If any component has ratio $\le 1/2$, then $I(P)\le D/2$. Among
components of ratio $>1/2$, the ratios lie in $\{3/4, 5/8, 9/16,\dots\}$
(with $3/4$ only for a single edge $K_2$ and $\le 5/8$ for all
components on $\ge 3$ vertices). Three or more nontrivial components
give ratio $\le (3/4)^3=27/64<1/2$; two nontrivial components of which
at least one has $\ge 3$ vertices give ratio $\le (5/8)(3/4)=15/32<1/2$.
Thus the only graphs exceeding $D/2$ are those in
Table~\ref{tab:cubes}. For every entry in the table, the stated count
is exact: for no edges, one star, or two disjoint edges, the graph is
a forest so Lemma~\ref{lem:cube-cover}(3) gives exact equality; for a
directed $3$-cycle plus $d-3$ isolated vertices, the $2^{d-3}$ choices
for the isolated coordinates force disjoint covers of size $5$ each,
giving $I(P)=5\cdot 2^{d-3}$.

For the $3D/4$ characterization, the unique table entry with ratio
$3/4$ is a single edge ($s=1$) plus $d-2$ isolated vertices. In
\eqref{eq:cube-normal} this decomposes $P$ as the Cartesian product of
a quadrilateral $\{x_1,x_2\ge 0,\ x_1+c_{12}x_2\le 1,\ x_2+c_{21}x_1\le 1\}$
(not a parallelogram since $c_{12}+c_{21}>0$) with $[0,1]^{d-2}$.
Conversely, any nonparallelogram quadrilateral $Q_2$ satisfies
$I(Q_2)=3$. Two directions never suffice, since a nonzero linear functional
that is nonnegative on both attains its maximum over $Q_2$ at a boundary point, which
neither direction serves. On the other hand, if both faces $H_1,H_2$ of $Q_2$ in
Lemma~\ref{lem:cube-dichotomy} were equal to $Q_2$, then both pairs of opposite edges would
be parallel. So some $H_i$ is an edge, and Lemma~\ref{lem:cube-dichotomy}(1) gives one light
for both endpoints of the opposite edge. One light for each endpoint of $H_i$ completes the
list. Hence $I(Q_2)\le 3$. For
$Q_2\times[0,1]^{d-2}$, no light serves vertices over two distinct corners
of $[0,1]^{d-2}$ (this would require opposite signs in a differing
cube coordinate) and each corner fiber needs $3$ lights, while
appending corner inward signs to a $3$-light cover of $Q_2$ attains
$3\cdot 2^{d-2}$.

Finally, to realize any prescribed directed graph $\vec{G}$ on $[d]$,
choose $c_{ij}>0$ on the prescribed arrows ($c_{ij}=0$ otherwise) so
that $\sum_{j\ne i}c_{ij}<1$ for every $i\in[d]$, and define $P$ by
\eqref{eq:cube-normal}. Then $P$ contains $[0,\varepsilon]^d$ for
small $\varepsilon>0$ (hence is full-dimensional), lies in $[0,1]^d$,
and never has both $x_i=0$ and $x_i+\sum_{j\ne i}c_{ij}x_j=1$ tight
simultaneously (since $\sum_{j\ne i}c_{ij}x_j\le\sum_{j\ne i}c_{ij}<1$).
For every $S\subseteq[d]$, setting $x_i=0$ for $i\notin S$ reduces the
upper equalities on $S$ to $x_S=\mathbf{1}-C_{SS}x_S$, where
$C_{SS}=(c_{ij})_{i,j\in S}$ with $c_{ii}=0$. Because
$C_{SS}$ has nonnegative entries and row sums strictly less than $1$,
the map $y\mapsto\mathbf{1}-C_{SS}y$ is a strict $\ell_\infty$
contraction of $[0,1]^S$ into $(0,1]^S$, yielding a unique fixed point
$x_S^*\in(0,1]^S$. Extending by $0$ off $S$ satisfies all remaining
upper inequalities strictly, and the $d$ tight equations form a
strictly diagonally dominant (hence nonsingular) linear system, giving
a simple vertex $v_S$. Conversely, any vertex of $P$ satisfies $d$
linearly independent tight inequalities among the $2d$ defining
inequalities; since opposite bounds cannot both be tight, it satisfies
exactly one tight bound per coordinate $i$, hence equals $v_S$ for a
unique $S\subseteq[d]$. Thus the vertex-facet incidence lattice of $P$
is identical to that of $[0,1]^d$, proving that $P$ is a combinatorial
$d$-cube realizing $\vec{G}$.
\end{proof}

\section{Anti-blocking bodies}
\label{sec:antiblocking}

Let $K\subset[0,1]^d$ be a normalized anti-blocking convex body, with
present corner family $C=\{S\subseteq[d] : 1_S\in K\}$ and minimal
missing corner antichain $H$. Set $D=2^d$ and
\[
  A_K = \{a\in\R_{\ge 0}^d : a\cdot z\le 1\text{ for all }z\in K\},
  \qquad
  \gamma(y) = \max_{a\in A_K} a\cdot y \quad (y\in\R_{\ge 0}^d).
\]
Because $e_1,\dots,e_d\in K$, every $a\in A_K$ satisfies
$0\le a_i\le 1$, so $A_K\subseteq[0,1]^d$ is compact and $\gamma$ is
continuous and coordinatewise nondecreasing on $\R_{\ge 0}^d$.

\begin{lemma}[Exact sign criterion for anti-blocking bodies]
\label{lem:ab-criterion}
For $y\in\R_{\ge 0}^d$, we have $y\in K$ if and only if
$\gamma(y)\le 1$, and $y\in\intr(K)$ if and only if $y_i>0$ for all
$i\in[d]$ and $\gamma(y)<1$. For $x\in K$, write
$S(x)=\{i\in[d] : x_i>0\}$, and say that $T\subseteq[d]$ \emph{serves}
$x$ if
\begin{equation}
  T\subseteq S(x) \qquad\text{and}\qquad
  \gamma(x_{[d]\setminus T}) < 1,
  \label{eq:ab-serve}
\end{equation}
where $x_{[d]\setminus T}$ denotes $x$ with its entries in $T$ set to
zero. Then $I(K)$ equals the minimum number of subsets $T\subseteq[d]$
needed to serve every $x\in K$. In particular, $I(K)\ge|C|$.
\end{lemma}

\begin{proof}
If $y\in\R_{\ge 0}^d\setminus K$, strict separation yields $b\in\R^d$
with $b\cdot y>\mu=\max_{z\in K}b\cdot z$. Let $b_+$ be the positive
part of $b$ ($(b_+)_i=\max(b_i,0)$). For any $z\in K$, replacing the
entries where $b_i<0$ by $0$ yields $z'\in K$ by downward closure, so
$b_+\cdot z=b\cdot z'\le\mu$, whereas $b_+\cdot y\ge b\cdot y>\mu\ge 0$
(since $0\in K$). In particular $b_+\ne 0$, so $\mu\ge\max_i(b_+)_i>0$,
and $a=b_+/\mu\in A_K$ witnesses $\gamma(y)\ge a\cdot y>1$. Thus
$y\in K\iff\gamma(y)\le 1$. If $y\in\intr(K)$, then $y>0$
coordinatewise and $(1+\varepsilon)y\in K$ for some $\varepsilon>0$, so
$\gamma(y)\le(1+\varepsilon)^{-1}<1$ by positive homogeneity of $\gamma$.
Conversely, if $y>0$ and $\gamma(y)<1$, then $y\in\intr(K)$ by continuity of $\gamma$.

For necessity in~\eqref{eq:ab-serve}, suppose a direction $v\in\R^d$
illuminates $x\in K$ ($x+tv\in\intr(K)$ for small $t>0$), and let
$T=\{i\in[d] : v_i<0\}$. Any $i\notin S(x)$ has $x_i=0$ and requires
$v_i>0$, so $T\subseteq S(x)$. If $\gamma(x_{[d]\setminus T})=1$, then
some $a\in A_K$ attains $a\cdot x_{[d]\setminus T}=1$; since
$a\cdot x\le 1$ and $x_i>0$ on $T$, we must have $a_i=0$ for all
$i\in T$. Then $a\cdot v=\sum_{i\notin T}a_i v_i\ge 0$, so
$a\cdot(x+tv)\ge 1$ for all $t>0$, contradicting $x+tv\in\intr(K)$.

For sufficiency, let $\mathcal{T}$ be a finite family of subsets
serving every $x\in K$, and for $T\in\mathcal{T}$ and $M>0$ let
$v^{(M)}(T)$ have entry $-M$ on $T$ and $+1$ on $[d]\setminus T$. Fix
$x\in K$ served by $T\in\mathcal{T}$, and let
$A_x=\{a\in A_K : a\cdot x=1\}$ (compact). If $A_x=\emptyset$, then
$\gamma(x)<1$ and $v^{(1)}(T)$ illuminates $x$ (since $T\subseteq S(x)$
gives positive entry off $S(x)$). If $A_x\ne\emptyset$, every
$a\in A_x$ has $\sum_{i\in T}a_i>0$ (otherwise
$a\cdot x_{[d]\setminus T}=a\cdot x=1$), so $T\ne\emptyset$ and
compactness of $A_x$ gives $\delta=\min_{a\in A_x}\sum_{i\in T}a_i>0$.
Since $e_i\in K$ forces $a_i\le 1$ for all $a\in A_K$, choosing
$M>d/\delta$ makes
$a\cdot v^{(M)}(T)\le (d-|T|)-M\delta\le d-1-M\delta<-1<0$ on $A_x$,
and by continuity $a\cdot v^{(M)}(T)<0$ on an open neighborhood $U_x$
of $A_x$ in $A_K$, while $a\cdot x$ is bounded strictly below $1$ on
the compact remainder $A_K\setminus U_x$. Hence for all sufficiently
small $t>0$, $x+tv^{(M)}(T)>0$ and $\gamma(x+tv^{(M)}(T))<1$, so
$v^{(M)}(T)$ illuminates $x$.

By openness of $\intr(K)$, $v^{(M)}(T)$ continues to illuminate every
$x'$ in a relative neighborhood of $x$ in $K$. Moreover, illumination
by $v^{(M)}(T)$ persists if $M$ is increased to $M'\ge M$: if
$x'+tv^{(M)}(T)\in\intr(K)$ ($t>0$), then $x'_i>0$ for all $i\in T$,
so choosing $t'\in(0,t]$ small enough that $x'_i-t'M'>0$ on $T$ gives
$0<x'+t'v^{(M')}(T)\le x'+t'v^{(M)}(T)\in\intr(K)$ by convexity,
whence $\gamma(x'+t'v^{(M')}(T))\le\gamma(x'+t'v^{(M)}(T))<1$.
Covering the compact set $K$ by finitely many such neighborhoods and
taking the largest required $M$ yields $|\mathcal{T}|$ directions
illuminating $K$.

Finally, for any $S\in C$ we have $x=1_S\in K$. If $T\subseteq S$
misses some $i\in S\setminus T$, then $e_i\in A_K$ gives
$\gamma((1_S)_{[d]\setminus T})\ge 1$. Thus $1_S$ is served only by
$T=S$, proving $I(K)\ge|C|$.
\end{proof}

Only finitely many sets $T$ are possible lights, but the criterion still
quantifies over all points $x$ of an arbitrary convex body. It is not an algorithm.

We use the following sufficient test for~\eqref{eq:ab-serve}. At any
$x\in K$ with support $S=S(x)$, let $J=\{i\in[d] : x_i=1\}$. Then
$1_J\le x\in K$, so $J\in C$. If $R\subseteq S\setminus J$ is present
($R\in C$), then $\lambda=\max_{i\in R}x_i<1$ (taking $\lambda=0$ if
$R=\emptyset$) satisfies $x_R\le\lambda 1_R$, so
$\gamma(x_R)\le\lambda\gamma(1_R)\le\lambda<1$; hence $T=S\setminus R$
serves $x$.

\begin{proof}[Proof of Theorem~\ref{thm:antiblocking}]
\textbf{(1) and (2).} If $H=\emptyset$, then $1_{[d]}\in K$ and
downward closure gives $K=[0,1]^d$, so $I(K)=D$. Otherwise every
$A\in H$ has $|A|\ge 2$ since all singletons are present.

For any $A\in H$, omit all $T\supseteq A$ ($2^{d-|A|}$ sets). Given
$x\in K$ with support $S$ and $J=\{i : x_i=1\}\in C$: if
$S\supseteq A$, then $A\not\subseteq J$, so picking $i\in A\setminus J$
(with $\{i\}\in C$) gives $T=S\setminus\{i\}$ serving $x$ and not containing
$A$; if $S\not\supseteq A$, take $T=S$. Thus $I(K)\le D-2^{d-|A|}$.
Taking $|A|=k$ proves $I(K)\le D-2^{d-k}$. When $H=\{A\}$, the omitted
sets are precisely the missing sets, so $|C|=D-2^{d-k}$ forces
equality; for any $A$ of size $k\ge 2$, the body
$[0,1]^d\cap\{\sum_{i\in A}x_i\le k-1/2\}$ realizes $H=\{A\}$.

For the parity estimate, partition $2^{[d]}\setminus C$ into even-size
and odd-size missing sets and omit the larger parity class (of size at
least $\lceil(D-|C|)/2\rceil$). If $S(x)$ lies in the omitted class,
it is missing so $S(x)\not\subseteq J$; removing any
$i\in S(x)\setminus J$ produces a set $T$ of the opposite parity
serving $x$. Hence
$I(K)\le D-\lceil(D-|C|)/2\rceil=\lfloor(D+|C|)/2\rfloor$.

Next suppose $A,B\in H$ are distinct and every cross pair $\{i,j\}$
($i\in A\setminus B$, $j\in B\setminus A$) is present. Omit all $T$
containing $A$ or $B$. Given $x\in K$: if $S$ contains neither $A$ nor $B$, take $T=S$. If $S$ contains only one of
$A,B$, remove one element of that set outside $J$ as above. If $S$
contains both $A$ and $B$: when $(A\cap B)\setminus J\ne\emptyset$,
remove one element of $(A\cap B)\setminus J$; otherwise
$A\cap B\subseteq J$, so there exist $i\in A\setminus J\subseteq A\setminus B$
and $j\in B\setminus J\subseteq B\setminus A$, and removing the
present pair $R=\{i,j\}$ gives $T=S\setminus\{i,j\}$ serving $x$ and
containing neither $A$ nor $B$. Because $H$ is an antichain, $B$ is not
among the supersets of $A$, so this saves strictly more than
$2^{d-|A|}$. When $k\ge 3$ all pairs are present, and when $k=2$ with
a unique missing pair $A$ and another $B\in H$, no cross pair can
equal $A$; in both cases $|H|\ge 2$ implies $I(K)<D-2^{d-k}$.

Now assume $H$ contains at least two missing pairs:
\begin{itemize}
\item \emph{Missing triangle} $\{1,2\},\{2,3\},\{1,3\}\in H$: omit
  every $T$ with $|T\cap\{1,2,3\}|=2$ ($3\cdot 2^{d-3}=3D/8$ sets).
  If $|S\cap\{1,2,3\}|=2$, that pair is missing, so removing one of
  its two elements outside $J$ lowers the intersection size to $1$;
  all other $S$ use $T=S$. Thus $I(K)\le 5D/8$.
\item \emph{Adjacent missing pairs} $\{1,2\},\{1,3\}\in H$ with
  $\{2,3\}\in C$: the unique cross pair $\{2,3\}$ is present, so the
  two-set omission discards all $T$ containing $\{1,2\}$ or $\{1,3\}$,
  saving $2^{d-2}+2^{d-2}-2^{d-3}=3D/8$ and giving $I(K)\le 5D/8$.
\item \emph{Disjoint missing pairs} $\{1,2\},\{3,4\}\in H$ with all
  four cross pairs present (if a cross pair is missing, it shares exactly one element with
  $\{1,2\}$, and one of the first two cases applies): the two-set omission saves
  $2^{d-2}+2^{d-2}-2^{d-4}=7D/16$, giving $I(K)\le 9D/16<5D/8$.
\end{itemize}
This proves~(2) and completes the equality characterization in~(1).
Sharpness at $5D/8$ for $d\ge 3$ is attained by
\[
  \{x\in\R_{\ge 0}^3 : x_1+x_2\le 1,\ x_2+x_3\le 1,\ x_3+x_1\le 1\}
  \times [0,1]^{d-3}.
\]
In the $3$-dimensional factor, the four present corners
$\emptyset,\{1\},\{2\},\{3\}$ require four distinct sign sets, while
$x=(1/2,1/2,1/2)$ has all three pair sums equal to $1$, so any $T$
serving $x$ must meet all three pairs and hence have $|T|\ge 2$,
forcing a fifth set; each $[0,1]$ factor doubles the count.

\textbf{(3).} Assume that for every $A\in H$ there is $i\in A$ with no
$B\in H$ satisfying $B\cap A=\{i\}$. (If $|H|\le k$, failure at some
$A\in H$ would produce $|A|\ge k$ distinct sets $B_i\in H$ with
$B_i\cap A=\{i\}$, all distinct from $A$, giving $|H|\ge k+1$.)
At any $x\in K$, every $B\in H$ contained in $S=S(x)$ meets
$S\setminus J$ because $J\in C$. Let $R\subseteq S\setminus J$ be an
inclusion-minimal subset meeting every $B\in H$ contained in $S$. Then
$T=S\setminus R$ contains no member of $H$, hence $T\in C$. If $R$
contained some $A\in H$, then minimality of $R$ would provide for each
$i\in A$ a member $B_i\in H$ with $B_i\cap R=\{i\}$, hence
$B_i\cap A=\{i\}$, contradicting the hypothesis. Thus $R\in C$ too, so
$T\in C$ serves $x$, giving $I(K)\le|C|$ and hence $I(K)=|C|$.

\textbf{(4).} Fix $C$ downward closed containing $\emptyset$ and all
singletons, and set $K_0=\conv\{1_S : S\in C\}$. Because $C$ is
downward closed, $K_0=\conv(\bigcup_{S\in C}[0,1_S])$, which is
downward closed (scaling coordinatewise inside convex combinations
preserves membership in each box $[0,1_S]$). No absent binary corner
$1_U$ ($U\notin C$) can belong to $K_0$ since $1_U$ is an extreme
point of $[0,1]^d$. Moreover, every $x\in K_0$ is a convex combination
of present corners, so $x=\lambda 1_S+(1-\lambda)x'$ with $S\in C$, $\lambda>0$ and $x'\in K_0$. If
$1_S+\varepsilon v\in\intr(K_0)$, then $x+\lambda\varepsilon v\in\intr(K_0)$, so a light for
$1_S$ also serves $x$. Hence $I(K_0)=|C|$, attaining the lower bound of Lemma~\ref{lem:ab-criterion}.

For sufficiency, assume $[d]\setminus F\in C$ for every
inclusion-maximal $F\in C$. Given any realization $K$ and any
$x\in K$, extend $J=\{i : x_i=1\}\in C$ to a maximal member $F\in C$,
and set $T=F\cap S(x)\in C$. Then
$R=S(x)\setminus T=S(x)\setminus F\subseteq [d]\setminus F$ lies in
$C$ by downward closure and is disjoint from $J$, so $T\in C$ serves $x$, giving
$I(K)=|C|$.

For necessity, suppose $J\in C$ is inclusion-maximal and
$R=[d]\setminus J\notin C$. Put $\lambda=1-1/(2d)$,
$x=1_J+\lambda 1_R$, and $K=\conv(K_0\cup[0,x])$. As the convex hull
of two downward-closed sets, $K$ is downward closed, and its only
binary corners are those of $K_0$ and $[0,x]$ (since every binary
vector is extreme in $[0,1]^d$); the binary corners in $[0,x]$ are
precisely $1_U$ with $U\subseteq J$, all in $C$, so $K$ has present
corner family $C$. Suppose $T\in C$ serves $x$. Since $x_i=1$ on $J$,
we must have $J\subseteq T$; maximality of $J$ in $C$ forces $T=J$.
Now evaluate $1_R\cdot z$ on $K$: on every present corner $1_U$
($U\in C$), $R\not\subseteq U$ gives $1_R\cdot 1_U\le |R|-1$, whereas
on $[0,x]$ the maximum is $1_R\cdot x=\lambda|R|=|R|-|R|/(2d)>|R|-1$
(as $|R|\le d$). Hence $a=(\lambda|R|)^{-1}1_R\in A_K$, and
$a\cdot x_{[d]\setminus J}=a\cdot(\lambda 1_R)=1$, so
$\gamma(x_{[d]\setminus J})=1$, contradicting~\eqref{eq:ab-serve}.
So no member of $C$ serves $x$. By the proof of Lemma~\ref{lem:ab-criterion}, every family
that serves all points of $K$ contains $C$, so it needs a further set, and $I(K)>|C|$.
\end{proof}

\section{Lifting from a projection}
\label{sec:lifting}

Let $K\subset\R^d$ be a convex body, $E\subset\R^d$ a subspace
with $0<r=\dim E<d$, $\pi:\R^d\to\R^d/E$ the quotient map, $Q=\pi K$,
and fix a linear splitting $\R^d\cong E\oplus(\R^d/E)$.

\begin{lemma}[Uniform tilt]
\label{lem:uniform-tilt}
Let $A\subset E$ be a compact convex body of dimension $r$ satisfying
\eqref{eq:normal-lift}, and let $X\subseteq\bd K$ be compact. Suppose
$\{(u_i,v_i)\}_{i=1}^m$ is a finite list of directions in
$E\oplus(\R^d/E)$ such that for every $x\in X$, choosing $a_x\in A$
as in~\eqref{eq:normal-lift}, the pair $(a_x,\pi x)\in A\times Q$ is
served in $A\times Q$ by some $(u_i,v_i)$, and the same holds for
every limit point of $\{(a_x,\pi x) : x\in X\}$. Then
$\{(u_i,\varepsilon v_i)\}_{i=1}^m$ illuminates $X$ in $K$ for all
sufficiently small $\varepsilon>0$. In particular,
$I(K)\le I(A\times Q)\le I(A)I(Q)$.
\end{lemma}

\begin{proof}
Suppose to the contrary that there exist $\varepsilon_j\downarrow 0$
and points $x_j\in X$ unserved by $\{(u_i,\varepsilon_j v_i)\}_{i=1}^m$.
Set $a_j=a_{x_j}\in A$ as fixed in the hypothesis. By
compactness of $X$ and $A$, pass to a subsequence with $x_j\to x\in X$
and $a_j\to a\in A$. By hypothesis, some $(u_i,v_i)$ serves
$(a,\pi x)$ in $A\times Q$, meaning $u_i$ serves $a$ in $A$ and $v_i$
serves $\pi x$ in $Q$. Here $u_i$ or $v_i$ may be zero if $a$ or $\pi x$ is an
interior point. By openness of entering $\intr(A)$, the same
$u_i$ serves $a_j$ in $A$ for all sufficiently large $j$.

Because $(u_i,\varepsilon_j v_i)$ fails to serve $x_j$ in $K$, there
is a unit outward normal $n_j\in N_K(x_j)$ with
$n_j(u_i,\varepsilon_j v_i)\ge 0$. By~\eqref{eq:normal-lift},
$n_j|_E\in N_A(a_j)$, so $n_j(u_i,0)\le 0$ for all large $j$ (as $u_i$
serves $a_j$ in $A$). Passing to a further subsequence, $n_j\to n$, a
unit outward normal in $N_K(x)$. The inequalities
$n_j(u_i,0)\le 0$ and $n_j(u_i,0)+\varepsilon_j n_j(0,v_i)\ge 0$ imply
$n_j(0,v_i)\ge 0$ for all large $j$. In the limit they give $n(u_i,0)=0$ and
$n(0,v_i)\ge 0$. Since $n_j|_E\in N_A(a_j)$, taking
limits in the supporting inequalities yields $n|_E\in N_A(a)$. Because
$u_i$ serves $a$ in $A$ and $n|_E(u_i)=0$, we must have $n|_E=0$.
Hence $n$ descends to a nonzero outward supporting functional of $Q$
at $\pi x$ with $n(0,v_i)\ge 0$, contradicting that $v_i$ serves
$\pi x$ in $Q$.

Applying this to $X=\bd K$ and an optimal illuminating list for
$A\times Q$ gives $I(K)\le I(A\times Q)$. Taking all pairs
$(u,v)\in \mathcal{D}_A\times \mathcal{D}_Q$ from illuminating lists for $A$ and $Q$ (and
shortening steps so both components enter the respective interiors
simultaneously) illuminates $A\times Q$, giving
$I(A\times Q)\le I(A)I(Q)$.
\end{proof}

\begin{lemma}[One non-opposing direction and parallelotope rigidity]
\label{lem:one-dir}
Let $e\in\R^d\setminus\{0\}$ satisfy the condition
\begin{equation}
  \text{at no }x\in\bd K\text{ do two functionals in }N_K(x)
  \text{ take strictly opposite signs on }e.
  \label{eq:one-dir}
\end{equation}
Let $E=\R e$, $\pi:\R^d\to\R^d/E$, and $Q=\pi K$.
\begin{enumerate}
\item Condition~\eqref{eq:normal-lift} holds with $A=[0,e]\subset E$,
  so $I(K)\le 2I(Q)$. Moreover, if $\mathcal{D}$ is a finite list of directions
  serving $\pi X$ in $Q$ for a compact $X\subseteq\bd K$, then
  $\{\pm e+\varepsilon\,\mathrm{lift}(v) : v\in \mathcal{D}\}$ illuminates $X$
  in $K$ for all sufficiently small $\varepsilon>0$, where $\mathrm{lift}(v)=(0,v)$ in the
  fixed splitting.
\item If $Q$ is a $(d-1)$-dimensional parallelotope, then
  $I(K)\le 2^d-1$ unless $K$ is itself a parallelotope.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) At any $x\in\bd K$, by~\eqref{eq:one-dir}, all functionals in
$N_K(x)$ have the same weak sign on $e$ (all $\ge 0$, or all $\le 0$).
Choosing $a_x=e$ in the former case and $a_x=0$ in the latter gives
$n|_E\in N_{[0,e]}(a_x)$ for all $n\in N_K(x)$, establishing
\eqref{eq:normal-lift}. Since $I([0,e])=2$, Lemma~\ref{lem:uniform-tilt}
yields $I(K)\le 2I(Q)$, and for compact $X\subseteq\bd K$, every pair
$(a_x,\pi x)$ and every limit point thereof lies in
$\{0,e\}\times\pi X$, which is served in $[0,e]\times Q$ by
$\{\pm e\}\times \mathcal{D}$.

(2) Normalize $Q=[0,1]^{d-1}$ and write $K$ in coordinates
$(y,t)\in\R^{d-1}\times\R$ with $e=(0,1)$. For each corner
$q\in\{0,1\}^{d-1}$, the fiber $F_q=K\cap\pi^{-1}(q)$ is a closed interval
in direction $e$ (possibly a single point).

Suppose first that some corner fiber $F_q$ is illuminated by a single
ambient direction $w$ (automatic if $F_q$ is a singleton, or if its
two endpoints are illuminated by a common direction $w$, by
convexity). Since the set of points illuminated by $w$ is open in
$\bd K$, the unserved set $X\subseteq\bd K$ is compact and $\pi X$
avoids $q$. Every point of $Q\setminus\{q\}$ is served in $Q$ by one
of the $2^{d-1}-1$ inward sign vectors of the corners
$q'\in\{0,1\}^{d-1}\setminus\{q\}$ (any coordinate $j$ with
$y_j\in(0,1)$ allows either sign). Applying~(1) to $X$ yields a total
of at most $1+2(2^{d-1}-1)=2^d-1$ directions illuminating $K$.

Otherwise, every corner fiber $F_q$ is a nondegenerate segment whose
endpoints $p,p'$ admit no common illuminating direction. Write
$p'-p=\lambda_q e$ with $\lambda_q>0$. The open sets $U-p$ and $U-p'$
are disjoint, since any common vector $v$ illuminates both $p$ and
$p'$. Separating them yields a nonzero linear functional $\ell$ on
$\R^d$ with $\ell(u-p)\ge\ell(u'-p')$ for all $u,u'\in U$, so
$\ell(p')-\ell(p)\ge\max_K\ell-\min_K\ell$. Since $p,p'\in K$,
equality holds, so $\ell$ attains its full width on $K$ between $p$
and $p'$. Because $p'-p=\lambda_q e$ with $\lambda_q>0$, $\ell(e)>0$.
Normalizing $\ell(e)=1$ writes $\ell(y,t)=t-\alpha(y)$ with $\alpha$
linear on $\R^{d-1}$, confining $K$ to the slab
\[
  \alpha(y)+c \le t \le \alpha(y)+c+\lambda_q,
\]
where $\lambda_q$ is the $t$-length of the corner fiber $F_q$.
Choosing $q$ to minimize $\lambda_q$ forces every corner fiber to have
length at most $\lambda_q$, hence equal to $\lambda_q$, and to span
the entire slab over its corner. By convexity, $K$ contains the entire
sheared prism $\{(y,t) : y\in[0,1]^{d-1},\ \alpha(y)+c\le t\le\alpha(y)+c+\lambda_q\}$
and is contained in it, so $K$ is a parallelotope.
\end{proof}

\begin{lemma}[Missing-corner orthant saving]
\label{lem:orthant-saving}
Let $B\subset\R^r$ ($r\ge 1$) be a compact convex body whose
coordinate bounding box is $[0,1]^r$. Suppose that for every
$x\in\bd B$, all nonzero functionals in $N_B(x)$ lie in a single
closed orthant (which may depend on $x$). Then $I(B)\le 2^r$, with
equality if and only if $B=[0,1]^r$.
\end{lemma}

\begin{proof}
At any $x\in\bd B$, every vector in the open orthant opposite to the
closed orthant containing $N_B(x)$ has strictly negative pairing with
every nonzero $n\in N_B(x)$, hence illuminates $x$. Choosing one
vector per open orthant gives $I(B)\le 2^r$. If $B\ne[0,1]^r$, some
corner of $[0,1]^r$ is missing from $B$ by convexity; reflecting
coordinates makes this the all-ones corner $(1,\dots,1)$ (requiring
$r\ge 2$). Set $\delta=\min_{x\in B}\max_{1\le i\le r}(1-x_i)>0$ and
pick $\varepsilon\in(0,\delta)$. Form a list of $2^r-1$ directions by
omitting the negative open orthant $(-\infty,0)^r$, choosing for each
$i\in[r]$ the direction $w^{(i)}$ with $w^{(i)}_i=\varepsilon$ and
$w^{(i)}_j=-1$ for $j\ne i$, and choosing one arbitrary direction from
each remaining open orthant. Every $x\in\bd B$ whose nonzero outward
normals lie in any orthant other than $\R_{\ge 0}^r$ is illuminated by
the chosen vector in its opposite orthant. If $N_B(x)\subseteq\R_{\ge 0}^r$,
pick $i$ with $1-x_i\ge\delta$. If $w^{(i)}$ failed to illuminate $x$,
some nonzero $n\in N_B(x)$ (all $n_j\ge 0$) would satisfy
$\varepsilon n_i\ge\sum_{j\ne i}n_j$, forcing $n_i>0$. Taking $y\in B$
with $y_i=1$ (possible since $[0,1]^r$ is the bounding box) gives
$n\cdot(y-x)\le 0$, so
\[
  \delta n_i \le (1-x_i)n_i \le \sum_{j\ne i} n_j(x_j-y_j)
  \le \sum_{j\ne i} n_j \le \varepsilon n_i,
\]
contradicting $\varepsilon<\delta$. Thus $I(B)\le 2^r-1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lifting}]
The inequalities~\eqref{eq:lift-ineq} follow from
Lemma~\ref{lem:uniform-tilt}. Assume $A$ and $Q$ satisfy the ordinary
Hadwiger assertion. If $A$ is not a parallelotope, then
$I(A)\le 2^r-1$, so $I(K)\le(2^r-1)2^{d-r}<2^d$ (and $K$ cannot be a
parallelotope, which has $I=2^d$).

Suppose now that $A$ is a parallelotope in $E$, with linearly
independent edge directions $e_1,\dots,e_r$. At any point $a\in A$,
no two outward normals in $N_A(a)$ take strictly opposite signs on any
edge direction $e_i$; by~\eqref{eq:normal-lift}, each $e_1,\dots,e_r$
satisfies~\eqref{eq:one-dir} on $K$. Moreover, quotienting $K$ by
$\R e_1$ preserves~\eqref{eq:one-dir} for the images of
$e_2,\dots,e_r$, because any outward normal of the quotient body pulls
back to an outward normal at every point of its fiber. Starting from
$Q$ and lifting one dimension at a time via Lemma~\ref{lem:one-dir},
any strict saving $I<2^{\dim}$ persists at every subsequent step by
Lemma~\ref{lem:one-dir}(1), while if the quotient at a step is a
parallelotope, Lemma~\ref{lem:one-dir}(2) yields either a strict
saving or a parallelotope at the next step. Thus $K$ satisfies the
ordinary Hadwiger assertion.
\end{proof}

\begin{corollary}[Applications of Theorem~\ref{thm:lifting}]
\label{cor:lift-apps}
Let $K$, $E$, $r$, $\pi$ and $Q$ be as at the beginning of this section.
\begin{enumerate}
\item \emph{Minkowski sums:} If $K=A+B$ for a compact convex body
  $A\subset E$ ($\dim A=\dim E=r$) and any compact convex set
  $B\subset\R^d$ (with $\dim\pi B=d-r$), then~\eqref{eq:normal-lift} holds, so
  $I(K)\le I(A\times\pi B)\le I(A)I(\pi B)$ and the ordinary Hadwiger
  assertion for $A$ and $\pi B$ implies it for $K$.
\item \emph{Non-opposing chords:} Condition~\eqref{eq:one-dir} holds
  whenever every line parallel to $e$ meeting $K$ meets $K$ in a
  nondegenerate segment (or, at a singleton intersection, has one of
  its two rays in the closed tangent cone); for a polytope, a
  nondegenerate chord through every vertex suffices. Consequently,
  $d-2$ independent directions satisfying~\eqref{eq:one-dir} (or
  chosen successively on quotients) imply the ordinary Hadwiger
  assertion for $K$, by the iteration in the proof of Theorem~\ref{thm:lifting}, since
  every $2$-dimensional body satisfies it (for $d=2$ this is the planar case itself).
\item \emph{Tangential zonotope lifts:} If $m>r$ pairwise nonparallel
  vectors $v_1,\dots,v_m$ spanning $E$ all satisfy~\eqref{eq:one-dir},
  then~\eqref{eq:normal-lift} holds with the non-parallelotope
  zonotope $A=\sum_{j=1}^m[0,v_j]$, giving $I(K)\le(2^r-1)I(Q)$ (and
  in particular $I(K)<2^d$ whenever $I(Q)\le 2^{d-r}$).
\end{enumerate}
\end{corollary}

\begin{proof}
(1) Every $x\in\bd(A+B)$ writes as $x=a+b$ ($a\in A,b\in B$), and any
$n\in N_{A+B}(x)$ maximizes separately on $A$ at $a$ and on $B$ at
$b$, so $n|_E\in N_A(a)$.

(2) If $x+\delta e\in K$ ($\delta>0$) then $n(e)\le 0$ for all
$n\in N_K(x)$; if $x-\delta e\in K$ then $n(e)\ge 0$ for all
$n\in N_K(x)$; the same holds if $\pm e$ lies in the closed tangent
cone at $x$. Hence~\eqref{eq:one-dir} holds. For a polytope $K$, if
some $x\in\bd K$ violated~\eqref{eq:one-dir} with $n_+,n_-\in N_K(x)$
satisfying $n_+(e)>0>n_-(e)$, then picking any vertex $w$ of the
minimal face of $K$ containing $x$ gives $N_K(x)\subseteq N_K(w)$, so
$w$ would also violate~\eqref{eq:one-dir}; thus checking vertices
suffices.

The planar case is due to Levi \cite{L}. For completeness, we prove that every
convex body $Q\subset\R^2$ satisfies the ordinary Hadwiger
assertion ($I(Q)\le 4$, with equality iff $Q$ is a parallelogram, and
$I(Q)=3$ otherwise). Fix $u_0\in\intr(Q)$. At each $x\in\bd Q$, the
unit outward normals form a closed circular arc $A(x)\subset S^1$ of
length strictly less than $\pi$ (each pairs strictly negatively with
$u_0-x$). Any unit normal $n$ in the open interior of a nontrivial arc
$A(x)$ is a positive linear combination of two linearly independent
outward normals at $x$, hence exposes $x$ uniquely. The open interiors
of nontrivial arcs are therefore pairwise disjoint on $S^1$, so at
most countably many boundary points are nonsmooth. Because radial
projection from $u_0$ identifies $\bd Q$ homeomorphically with $S^1$,
the smooth boundary points are dense in $\bd Q$. Moreover, the
supporting halfplanes at smooth points determine $Q$: for any
$z\notin Q$, let $x\in\bd Q$ be the boundary point on $[u_0,z]$; unit
normals along a sequence of smooth points tending to $x$ have a
subsequential limit $n\in N_Q(x)$ satisfying $n(z-x)>0$, so a smooth
supporting halfplane strictly separates $z$ from $Q$.

By compactness of $Q$, the set $S_{\mathrm{sm}}\subseteq S^1$ of unit
outward normals at smooth points cannot lie in any closed semicircle.
By compactness of $S^1$ (indexing possible semicircle centers), a
finite subset $F\subseteq S_{\mathrm{sm}}$ already lies in no closed
semicircle; take $F$ inclusion-minimal. Consecutive circular gaps
between points of $F$ are all $<\pi$, and any two adjacent gaps sum to
at least $\pi$ (otherwise deleting their common point preserves the
property). Summing adjacent gap pairs yields $4\pi\ge |F|\pi$, so
$|F|=3$ or $|F|=4$ with $F$ consisting of two antipodal pairs
$\{\pm n_1,\pm n_2\}$. In the latter case, if another smooth normal
$n\in S_{\mathrm{sm}}\setminus F$ exists, it lies in one open gap
between two adjacent elements of $F$, and $n$ together with the
antipodes of that gap's endpoints has all three gaps $<\pi$; if no
such $n$ exists, the smooth supporting halfplane description makes $Q$
a parallelogram (which needs $4$ lights by pairwise antipodality of
its four vertices). Otherwise we obtain three smooth normals
$u_1,u_2,u_3\in S_{\mathrm{sm}}$ with all three gaps $<\pi$. None of
$u_1,u_2,u_3$ can lie in the open interior of a nontrivial arc $A(x)$
(since each $u_j$ supports $Q$ at a smooth point, contradicting unique
exposure at a nonsmooth $x$). Every arc $A(x)$ ($x\in\bd Q$) is
therefore contained in one of the three closed gaps between
$u_1,u_2,u_3$, and the negatives of the three gap bisectors illuminate
$Q$. Two directions never suffice, since a nonzero linear functional
that is nonnegative on both attains its maximum over $Q$ at a point that neither serves.

(3) Set $A=\sum_{j=1}^m[0,v_j]$. At any $x\in\bd K$, by
\eqref{eq:one-dir}, for each $j\in[m]$ all functionals in $N_K(x)$
have the same weak sign on $v_j$. Summing one witness $n^{(j)}\in N_K(x)$
for each $j$ where a strict sign occurs gives a functional
$n_0\in N_K(x)$ taking the exact same strict sign on every $v_j$ that
ever takes a strict sign (take $n_0=0$ if none do). Maximizing $n_0$
separately on each segment $[0,v_j]$ yields a point $a=\sum a_j\in A$
satisfying~\eqref{eq:normal-lift}. Choosing a basis among
$v_1,\dots,v_m$ expresses $A$ as the Minkowski sum of a parallelotope
$P_0$ with another segment $[0,v_{r+1}]$ not parallel to any edge of
$P_0$ (plus any remaining segments); normalizing the coordinate
bounding box of $A$ in the basis of $P_0$ to $[0,1]^r$, every normal
in $N_A(a)$ supports $P_0$ at its summand point and hence lies in a
single closed orthant, while $A\ne[0,1]^r$ because $A$ has at least
$m>r$ edge directions (for each $j\in[m]$, since the $v_k$ are
pairwise nonparallel, a generic linear functional $\ell\in E^*$
annihilating $v_j$ and nonzero on all $v_k$ for $k\ne j$ exposes an
edge of $A$ parallel to $v_j$). Lemma~\ref{lem:orthant-saving} gives $I(A)\le 2^r-1$,
and Theorem~\ref{thm:lifting} yields $I(K)\le(2^r-1)I(Q)$.
\end{proof}

\section{Projections that send vertices to vertices, and boxes over a base}
\label{sec:binary}

We begin with a known characterization of zonotopes (see Shephard
\cite{Sh}), which we need for Theorem~\ref{thm:binary-fibers}(2). We include a proof.

\begin{lemma}[Polytopes with centrally symmetric $2$-faces]
\label{lem:zonotope}
Let $Q\subset\R^k$ ($k\ge 1$) be a $k$-polytope all of whose $2$-faces
are centrally symmetric (including $Q$ itself when $k=2$). Then $Q$ is
a translate of a Minkowski sum $\sum_{j=1}^m[0,g_j]$ of segments,
where the $g_j$ are pairwise nonparallel edge vectors of $Q$.
\end{lemma}

\begin{proof}
For $k=1$, $Q$ is a segment. Assume $k\ge 2$. Fix an edge of $Q$ of
displacement $e$, and project $Q$ along $\R e$. The chosen edge is a
full fiber over a vertex of the projection (an exposing functional of
the edge descends to the quotient and exposes that vertex). Over any
projected edge adjacent to this vertex, the preimage in $Q$ is a
$2$-face whose two sides over the endpoint vertices are opposite
parallel sides, hence translates of each other by central symmetry of
the $2$-face. By connectedness of the $1$-skeleton of the projected
polytope, every vertex fiber over the projection is a translate of the
same segment; in particular, every edge of $Q$ parallel to $e$ has
displacement $\pm e$.

Choose one vector $g_1,\dots,g_m$ per unoriented edge direction of
$Q$. Off the finitely many hyperplanes $g_j^\perp\subset(\R^k)^*$, a
linear functional $\ell$ exposes a unique vertex $v(\ell)$ of $Q$,
locally constant on each chamber. Crossing a single wall $g_j^\perp$
generically exposes an edge of displacement $\pm g_j$, because every
edge in the maximizing face is parallel to $g_j$, so $\ell$ descends
to the projection along $g_j$ and exposes a single projected vertex
whose full fiber is a translate of $[0,g_j]$. Thus $v(\ell)$ jumps by
$+g_j$ when $\ell(g_j)$ changes sign from negative to positive. The
exposed-vertex map of the zonotope $Z=\sum_{j=1}^m[0,g_j]$ undergoes
the exact same jumps across the exact same walls. Because any two
generic functionals can be joined by a piecewise linear path crossing
one wall at a time (avoiding the finitely many codimension-$\ge 2$
intersections), $v(\ell)$ and the exposed-vertex map of $Z$ differ by
a fixed translation vector $c$. Since every vertex of a polytope is
exposed by a generic functional, $Q=c+Z$.
\end{proof}

\begin{lemma}[Normal-fan propagation without triangular $2$-faces]
\label{lem:normal-fan}
Let $K\subset\R^d$ be a $d$-polytope without triangular $2$-faces (including
$K$ itself when $d=2$), let
$\pi:\R^d\to\R^k$ ($1\le k<d$) be a projection with kernel $E$
($r=d-k$), and $Q=\pi K$. Suppose every vertex of $K$ projects to a
vertex of $Q$. Then:
\begin{enumerate}
\item $Q$ has no triangular $2$-faces (including $Q$ itself when $k=2$).
\item All vertex fibers $F_q=\{x\in E : (q,x)\in K\}$
  ($q\in\operatorname{vert}(Q)$) have the exact same normal fan and
  the same direction space in $E$.
\item If one vertex fiber $A$ has dimension $r$, then
  \eqref{eq:normal-lift} holds for every $x\in\bd K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Suppose $Q$ has a triangular $2$-face $T$ with vertices
$q_1,q_2,q_3$, and let $H=\pi^{-1}(T)\cap K$ (a face of $K$). Every
vertex of $H$ is a vertex of $K$, hence projects into $\{q_1,q_2,q_3\}$.
Choose a generic $\lambda\in E^*$ having a unique maximizer $x_i$ on
each $F_{q_i}$ ($i=1,2,3$). Because $q_1,q_2,q_3$ are affinely
independent, there is an affine function $\alpha$ on $\R^k$ with
$\alpha(q_i)=-\lambda(x_i)$ for $i=1,2,3$. The linear part of
$\alpha(q)+\lambda(x)$ maximizes on $H$ precisely at
$\conv\{(q_1,x_1),(q_2,x_2),(q_3,x_3)\}$, exposing a triangular
$2$-face of $H$ and hence of $K$, impossible.

(2) Let $[q_1,q_2]$ be an edge of $Q$, with preimage face
$H=\pi^{-1}([q_1,q_2])\cap K=\conv(\{q_1\}\times F_{q_1}\cup\{q_2\}\times F_{q_2})$.
No $\lambda\in E^*$ can expose a single point $x_1$ on $F_{q_1}$ and
an edge $[y_1,y_2]$ on $F_{q_2}$: adding an affine function of $q$
equalizing $\lambda(x_1)$ and $\lambda(y_1)=\lambda(y_2)$ would expose
the triangle $\conv\{(q_1,x_1),(q_2,y_1),(q_2,y_2)\}$ in $H$. More
generally, no $\lambda\in E^*$ can expose a single point $x_1$ on
$F_{q_1}$ and any positive-dimensional face $G$ on $F_{q_2}$:
perturbing $\lambda$ slightly in the direction of a functional on $E$
exposing an edge of $G$ preserves the unique maximizer $x_1$ on
$F_{q_1}$ and reduces to the forbidden point-plus-edge case.

Consequently, the open sets
$U_{F_q}=\{\lambda\in E^* : \lambda\text{ has a unique maximizer on }F_q\}$
coincide for $q_1$ and $q_2$. For any polytope $F\subset E$ (even of
dimension $<r$), $U_F$ is the disjoint union of the nonempty open
convex cones $C_v^\circ=\{\lambda\in E^* : \lambda(v)>\lambda(w)\ \forall w\in\operatorname{vert}(F)\setminus\{v\}\}$,
so the connected components of $U_F$ are precisely the cones
$C_v^\circ$, whose closures are the vertex normal cones $N_F(v)$. Thus
$F_{q_1}$ and $F_{q_2}$ have identical vertex normal cones (hence the
same normal fan), and the common lineality space of those cones is the
annihilator of their direction space, so their direction spaces
coincide as well. Connectedness of the $1$-skeleton of $Q$ propagates
both properties to all $q\in\operatorname{vert}(Q)$.

(3) Assume $\dim A=r$ for one vertex fiber $A$, hence for all vertex
fibers by~(2). Given $x\in\bd K$, choose a vertex $v=(q,y)$ of the
minimal face of $K$ containing $x$. Then $N_K(x)\subseteq N_K(v)$,
$q\in\operatorname{vert}(Q)$, and $y\in\operatorname{vert}(F_q)$.
Every $n\in N_K(v)$ restricts to $n|_E\in N_{F_q}(y)$; by equality of
normal fans, $N_{F_q}(y)=N_A(a)$ for the corresponding vertex
$a\in\operatorname{vert}(A)$, establishing~\eqref{eq:normal-lift}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:binary-fibers}]
\textbf{(1)} follows immediately from Lemma~\ref{lem:normal-fan} and
Theorem~\ref{thm:lifting}.

\textbf{(2)} Let the $k$ binary-valued affine functions serve as the
coordinates of $\pi:\R^d\to\R^k$. Then
$\pi(\operatorname{vert}(K))\subseteq\{0,1\}^k$, so every projected
vertex of $K$ is extreme in $[0,1]^k$ and hence a vertex of $Q=\pi K$,
and $\dim Q=k$ by linear independence of the linear parts. For $k=1$,
$Q=[0,1]$ immediately. For $k\ge 2$, $Q$ has no triangular $2$-faces
by Lemma~\ref{lem:normal-fan}(1). On any $2$-face $G$ of $Q$, choose
two coordinate projections injective together on $\aff(G)$; their
image is a convex polygon with vertices in $\{0,1\}^2$ and not a
triangle, hence the full square $[0,1]^2$, so $G$ is a parallelogram.
By Lemma~\ref{lem:zonotope}, $Q=c+\sum_{j=1}^m[0,g_j]$ for pairwise
nonparallel edge vectors $g_j$. Since $\operatorname{vert}(Q)\subseteq\{0,1\}^k$,
each $g_j$ has entries in $\{-1,0,1\}$, and because $\dim Q=k$, the
coordinate width of $Q$ in each coordinate $i\in[k]$ equals $1$, so
$\sum_{j=1}^m|(g_j)_i|=1$. Thus the nonempty supports of $g_1,\dots,g_m$
partition $[k]$; spanning $\R^k$ forces $m=k$ with singleton supports,
proving $Q=[0,1]^k$.

Now assume merely that $Q=[0,1]^k$ and every vertex of $K$ projects to
a corner. Fix a generic $\lambda\in E^*$ with unique maximizers
$x(q)\in F_q$ on all corners $q\in\{0,1\}^k$, and write
$s(q)=\lambda(x(q))$. On any coordinate $2$-face $S$ of $[0,1]^k$ with
corners $q_{00},q_{10},q_{01},q_{11}$ ($q_{00}+q_{11}=q_{10}+q_{01}$),
if $s(q_{00})+s(q_{11})\ne s(q_{10})+s(q_{01})$, then the four lifted
points $(q,s(q))\in\aff(S)\times\R$ form a tetrahedron. An upper
triangular facet of this tetrahedron is exposed by a linear form
$(\beta,1)$ with positive coefficient on the height coordinate. On the
preimage face $\pi^{-1}(S)\cap K$, the functional
$(q,x)\mapsto\beta\cdot q+\lambda(x)$ achieves its maximum precisely
on the convex hull of the three affinely independent points
$(q,x(q))$ over that upper triangle, exposing a triangular $2$-face of
$K$, impossible. Thus $s$ satisfies the identity
$s(q_{00})+s(q_{11})=s(q_{10})+s(q_{01})$ on every coordinate square for all generic $\lambda$, and hence for every
$\lambda\in E^*$ by density and continuity. Induction on Hamming
weight shows that $s|_{\{0,1\}^k}$ extends to a unique affine function
$\tilde{s}$ on $[0,1]^k$. For any $q\in[0,1]^k$: writing any
$(q,x)\in K$ as a convex combination of vertices of $K$ gives
$\lambda(x)\le\tilde{s}(q)$, while taking the same convex combination
of corner maximizers $x(u)$ for any convex presentation
$q=\sum_{u\in\{0,1\}^k} c_u u$ attains $\tilde{s}(q)$; hence
$\max_{x\in F_q}\lambda(x)=\tilde{s}(q)$.

The common direction space of the corner fibers must be all of $E$:
otherwise a nonzero $\lambda\in E^*$ annihilating it satisfies
$\max_{F_q}\lambda=\min_{F_q}\lambda=\tilde{s}(q)$ for every
$q\in[0,1]^k$, confining $K$ to the hyperplane $\lambda(x)=\tilde{s}(q)$
and contradicting $\dim K=d$. By~(1), the ordinary Hadwiger assertion
on one corner fiber $A$ implies it for $K$. For $r=1$, $A$ is a
segment (a $1$-box), and for $r=2$, either $A$ is a parallelogram (a
$2$-box) or a non-parallelogram polygon (for which $I(A)=3$ gives
$I(K)\le 3\cdot 2^{d-2}$); the box cases give $I(K)\le 3\cdot 2^{d-2}$
unless $K$ is a parallelotope by~(3) below.

\textbf{(3)} Let $Q\subset\R^k$ be any convex body and
$K=\{(q,x)\in Q\times\R^r : 0\le x_i\le f_i(q)\ \forall i\}$ with
affine $f_i\ge 0$ on $Q$, none identically zero. Then $f_i(q)>0$ for
every $q\in\intr(Q)$ (if $f_i(q_0)=0$ at an interior point, $f_i\ge 0$
on a ball forces $f_i\equiv 0$), so
$\intr(K)=\{(q,x) : q\in\intr(Q),\ 0<x_i<f_i(q)\ \forall i\}$.

Let $\mathcal{D}$ be any finite illuminating list for $Q$. For each $v\in \mathcal{D}$,
let $I_+(v)=\{i\in[r] : df_i(v)>0\}$ (of size $a(v)$), and form
$2^{r-a(v)}$ directions $(v,u)\in\R^k\times\R^r$ by fixing
$u_i\in(0,df_i(v))$ for every $i\in I_+(v)$ and letting the remaining
coordinates $i\notin I_+(v)$ range independently over two choices: one
value $u_i>0$ and one value $u_i<df_i(v)$. Given any $(q,x)\in\bd K$:
if $q\in\intr(Q)$, pick any $v\in \mathcal{D}$ (note $f_i(q)>0$ for all $i$); if
$q\in\bd Q$, pick $v\in \mathcal{D}$ serving $q$ in $Q$. For any $i$ with
$f_i(q)=0$, we have $q+tv\in\intr(Q)$ for small $t>0$, so
$f_i(q+tv)=t\,df_i(v)>0$, forcing $i\in I_+(v)$; then
$0<u_i<df_i(v)$ gives $0<x_i+tu_i<f_i(q+tv)$ for all $t>0$. For every
$i$ with $f_i(q)>0$, at most one of $x_i=0$ and $x_i=f_i(q)$ holds, so
selecting the matching choice of $u_i$ for each $i\notin I_+(v)$
yields $(q,x)+t(v,u)\in\intr(K)$ for all sufficiently small $t>0$.
This proves~\eqref{eq:affine-width-upper}.

Now specialize to $Q=[0,1]^k$. At any corner $q\in\{0,1\}^k$, let
$c=c(q)$ be the number of indices with $f_i(q)=0$; the fiber $F_q$ is
a box with $2^{r-c}$ vertices $(q,x)$ (all vertices of $K$). A
direction $(v,u)$ serving any vertex $(q,x)$ over $q$ must have $v$
pointing strictly into $[0,1]^k$ at $q$ (hence cannot serve any vertex
over a different corner $q'\ne q$). As above, $v$ automatically
satisfies $df_i(v)>0$ on all $c$ vanished indices, so at most
$a(v)-c\le a_*(q)-c$ of the $r-c$ nonvanishing indices satisfy
$df_i(v)>0$. On each of the remaining $(r-c)-(a(v)-c)=r-a(v)$
nonvanishing indices, $(v,u)$ can serve at most one of $x_i=0$ ($u_i>0$)
or $x_i=f_i(q)$ ($u_i<df_i(v)$). Hence $(v,u)$ serves at most
$2^{a_*(q)-c}$ of the $2^{r-c}$ vertices over $q$, requiring at least
$2^{r-c}/2^{a_*(q)-c}=2^{r-a_*(q)}$ directions over $q$. Summing over
$q\in\{0,1\}^k$ gives $I(K)\ge\sum_{q\in\{0,1\}^k}2^{r-a_*(q)}$. For the
reverse inequality, let $\mathcal{D}=\{v(q) : q\in\{0,1\}^k\}$ where $v(q)$
points strictly into $[0,1]^k$ at $q$ and realizes $a_*(q)$. Since $\mathcal{D}$
illuminates $[0,1]^k$, \eqref{eq:affine-width-upper} gives the
matching upper bound, establishing~\eqref{eq:box-exact}.

If all $f_i$ are constant (and positive), $K$ is a parallelotope.
Otherwise some $f_i$ is nonconstant affine on $[0,1]^k$, so at most
half the corners ($2^{k-1}$) maximize $f_i$; at every other corner $q$,
aiming toward an interior point of $[0,1]^k$ with larger $f_i$-value
yields a strictly inward $v$ with $df_i(v)>0$, hence $a_*(q)\ge 1$.
Thus~\eqref{eq:box-exact} gives
$I(K)\le 2^{k-1}\cdot 2^r + 2^{k-1}\cdot 2^{r-1}=3\cdot 2^{d-2}$.
Consequently, for an arbitrary base $Q$ satisfying the ordinary
Hadwiger assertion: if $Q$ is not a parallelotope, then
$I(K)\le 2^r I(Q)\le 2^r(2^k-1)<2^d$ (forcing $K$ not to be a
parallelotope); if $Q$ is a parallelotope, normalizing $Q=[0,1]^k$
gives $I(K)\le 3\cdot 2^{d-2}<2^d$ unless all $f_i$ are constant and
$K$ is a parallelotope.

Finally, if $K$ is a $d$-polytope without triangular $2$-faces
projecting onto $[0,1]^k$ with every vertex over a corner and one
corner fiber a parallelotope of dimension $r$, choose coordinates on
$E$ making that fiber a coordinate box. By Lemma~\ref{lem:normal-fan}(2),
every corner fiber is a coordinate box
$\prod_{i=1}^r[g_i(q),h_i(q)]$ ($g_i(q)<h_i(q)$). By~(2), the support
functions $h_i(q)$ and $-g_i(q)$ are affine on $[0,1]^k$, and for
every $q\in[0,1]^k$ every support functional on $F_q$ matches that of
the Minkowski average $\prod_{i=1}^r[g_i(q),h_i(q)]$, so
$F_q=\prod_{i=1}^r[g_i(q),h_i(q)]$. Applying the affine shear
$(q,x)\mapsto(q,x-g(q))$, $g=(g_1,\dots,g_r)$, puts $K$ in the exact form of~(3) with
positive affine widths $f_i(q)=h_i(q)-g_i(q)$.
\end{proof}

\begin{corollary}[Iterated affine-interval bundles]
\label{cor:bott}
Let $K_0\subset\R^{k_0}$ be any convex body satisfying the ordinary
Hadwiger assertion, and define $K_1,\dots,K_m$ recursively by
\[
  K_j = \{(y,t)\in K_{j-1}\times\R : 0\le t\le f_j(y)\}
  \qquad (1\le j\le m),
\]
where each $f_j$ is an affine function nonnegative and not identically
zero on $K_{j-1}$. Then $K_m$ satisfies the ordinary Hadwiger
assertion.
\end{corollary}

\begin{proof}
Induct on $j$ using Theorem~\ref{thm:binary-fibers}(3) with $r=1$ at
each step.
\end{proof}

\section{Convex bodies with varying anti-blocking fibers}
\label{sec:varying}

In this section we prove Theorem~\ref{thm:varying-fibers}. Let
$K\subset\R^k\times\R^r$ ($k,r\ge 1$) be a convex body with
projection $Q=\pi K\subset\R^k$ such that every fiber
$F_q=\{x\in\R^r : (q,x)\in K\}$ ($q\in Q$) lies in $\R_{\ge 0}^r$ and
is coordinatewise downward closed. In particular, $(q,0)\in K$ for
every $q\in Q$. Write $x_T$ for $x\in\R^r$ with entries outside
$T\subseteq[r]$ set to zero, and $\mathbf{1}\in\R^r$ for the all-ones
vector. For $x\in F_q$, say that $T\subseteq[r]$ is \emph{admissible}
at $(q,x)$ if
\begin{equation}
  T\subseteq\{i\in[r] : x_i>0\} \qquad\text{and}\qquad
  (1+s)(x-x_T)\in F_q \quad\text{for some }s>0.
  \label{eq:var-admissible}
\end{equation}
Note that $T=\{i : x_i>0\}$ is always admissible (since $x-x_T=0\in F_q$),
and when $\dim F_q=r$ and $F_q$ is normalized, \eqref{eq:var-admissible}
coincides with~\eqref{eq:ab-serve}.

\begin{lemma}[Interior fibers and varying-list lifting]
\label{lem:var-lift}
Let $X\subseteq K$ be compact. Suppose compact sets $Q_j\subseteq Q$
($1\le j\le N$) cover $\pi X$, each $v_j\in\R^k\setminus\{0\}$ serves
every point of $Q_j$ in $Q$, and $\mathcal{L}_j\subseteq 2^{[r]}$ are finite
lists such that every $(q,x)\in X$ admits some $j$ with $q\in Q_j$
and an admissible $T\in \mathcal{L}_j$. Then $X$ is illuminated in $K$ by at
most $\sum_{j=1}^N |\mathcal{L}_j|$ directions. In particular, $I(K)\le 2^r I(Q)$.
\end{lemma}

\begin{proof}
First, for every $z\in\intr(Q)$ there exists $w>0$ with
$(z,w)\in\intr(K)$: fix $(q_0,x_0)\in\intr(K)$ (so $x_0>0$); if
$z\ne q_0$, pick $q_1\in Q$ slightly beyond $z$ on the ray from $q_0$
through $z$, so $z=(1-\lambda)q_0+\lambda q_1$ ($\lambda\in(0,1)$),
and mix $(q_0,x_0)$ with $(q_1,0)\in K$ to obtain
$(z,(1-\lambda)x_0)\in\intr(K)$. Second, $\intr(K)$ is downward closed
on strictly positive fiber vectors: if $(z,w)\in\intr(K)$ and
$0<w'\le w$, choose $\rho\in(0,\min_i w'_i)$ with
$B((z,w),\rho)\subset\intr(K)$; for any $(z',y')\in B((z,w'),\rho)$
we have $0<y'\le y'+(w-w')$ and $(z',y'+(w-w'))\in B((z,w),\rho)\subset K$,
so $(z',y')\in K$ by fiberwise downward closure, proving
$(z,w')\in\intr(K)$.

Fix $j\in\{1,\dots,N\}$. For each $q\in Q_j$, choose $\tau>0$ with
$q+\tau v_j\in\intr(Q)$, pick $(q+\tau v_j,w)\in\intr(K)$, and choose
$\delta>0$ with $\tau\delta\mathbf{1}\le w$, so
$(q+\tau v_j,\tau\delta\mathbf{1})\in\intr(K)$. By openness of
$\intr(K)$ and downward closure on positive fiber vectors, the same
step $(q'+\tau v_j,\tau\delta'\mathbf{1})\in\intr(K)$ holds for $q'$
in a relative neighborhood of $q$ in $Q_j$ and all $\delta'\in(0,\delta]$.
By compactness of $Q_j$, taking a finite subcover and setting
$\delta_j=\min\delta>0$ ensures that for every $q\in Q_j$ there is
$\tau>0$ with $(q+\tau v_j,\tau\delta_j\mathbf{1})\in\intr(K)$.

Now fix $(q,x)\in X$ with witnesses $j$, $T\in \mathcal{L}_j$, $s>0$ for
\eqref{eq:var-admissible}, and $\tau>0$ as above. Setting $y=x-x_T$,
we have $(q,(1+s)y)\in K$. For any $b>0$ with $1-b-b/s>0$, the convex
combination
\[
  \Bigl(1-b-\frac{b}{s}\Bigr)(q,x) + \frac{b}{s}\bigl(q,(1+s)y\bigr)
  + b(q+\tau v_j,\tau\delta_j\mathbf{1})
  = (q,x) + b\tau\Bigl(v_j,\ \delta_j\mathbf{1} - \frac{1+1/s}{\tau}x_T\Bigr)
\]
lies in $\intr(K)$ because the third point lies in $\intr(K)$ and
$b>0$. Hence for any $M\ge\frac{1+1/s}{\tau}\max_i x_i$ (and
$M>\max_j\delta_j$), choosing $b>0$ small enough that $1-b-b/s>0$ and
$x_i+b\tau(\delta_j-M)>0$ for all $i\in T$ (possible since $x_i>0$ on
$T$, and vacuous for $T=\emptyset$), the vector
$(q,x)+b\tau(v_j,\delta_j\mathbf{1}-M 1_T)$ has strictly positive
fiber entries and lies coordinatewise below the interior point above in
the same fiber, hence belongs to $\intr(K)$.

For fixed $M>\max_j\delta_j$, the set of points $(q',x')\in X$
illuminated by $(v_j,\delta_j\mathbf{1}-M 1_T)$ is relatively open in
$X$, and every such point has $x'_i>0$ on $T$ (since $\delta_j-M<0$
and $x'_i+t(\delta_j-M)>0$). Moreover, illumination persists for any
$M'\ge M$: shortening $t'\in(0,t]$ so $x'_i+t'(\delta_j-M')>0$ on $T$
yields $(q',x')+t'(v_j,\delta_j\mathbf{1}-M' 1_T)\in\intr(K)$ by
convexity and downward closure of $\intr(K)$. Covering the compact set
$X$ by finitely many such open sets and taking the largest required
$M$ yields at most $\sum_{j=1}^N |\mathcal{L}_j|$ directions illuminating $X$.

Finally, let $\{v_1,\dots,v_m\}$ ($m=I(Q)$) be a minimum illuminating
list for $Q$. Because the subset of $Q$ illuminated by each $v_j$ is
relatively open in $Q$, regularity of the compact space $Q$ yields
compact sets $Q_j\subseteq Q$, all of whose points are served by $v_j$, with
$\bigcup_{j=1}^m Q_j=Q$. Taking $X=K$ and $\mathcal{L}_j=2^{[r]}$ gives
$I(K)\le 2^r I(Q)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:varying-fibers}]
\textbf{(1) and (2).} Lemma~\ref{lem:var-lift} proves the general
lifting bound and $I(K)\le 2^r I(Q)$. For the missing-set example
in~(2), let $A\subseteq[r]$ ($|A|=a\ge 2$) never form a
present corner of any fiber $F_q$ in which all $i\in A$ have positive
coordinate maximum $m_i(q)=\max_{y\in F_q}y_i>0$. Take $Q_j$ covering
$Q$ as at the end of Lemma~\ref{lem:var-lift} and set
$\mathcal{L}_j=\{T\subseteq[r] : A\not\subseteq T\}$ (size $2^r-2^{r-a}$). For
any $(q,x)\in K$ with support $S=\{i : x_i>0\}$: if $A\not\subseteq S$,
take $T=S\in \mathcal{L}_j$; if $A\subseteq S$, then $m_i(q)>0$ for all
$i\in A$, and by hypothesis $\sum_{i\in A}m_i(q)e_i\notin F_q$, so
some $i\in A$ satisfies $x_i<m_i(q)$. Since $m_i(q)e_i\in F_q$ by
downward closure, taking $T=S\setminus\{i\}\in \mathcal{L}_j$ gives
$x-x_T=x_i e_i$ and $(1+s)(x-x_T)=m_i(q)e_i\in F_q$ with
$s=(m_i(q)-x_i)/x_i>0$, verifying~\eqref{eq:var-admissible}. Thus
$I(K)\le (2^r-2^{r-a})I(Q)$. Sharpness holds on
$Q\times\bigl([0,1]^r\cap\{\sum_{i\in A}x_i\le a-\tfrac{1}{2}\}\bigr)$
with $Q=[0,1]^k$ by Theorem~\ref{thm:antiblocking}(1).

Now assume $Q$ satisfies the ordinary Hadwiger assertion. If $Q$ is
not a parallelotope, then $I(K)\le 2^r I(Q)\le 2^r(2^k-1)<2^{k+r}$,
so $K$ is not a parallelotope either. Suppose now that $Q$ is a
parallelotope; normalize $Q=[0,1]^k$.

Fix any corner $q\in\{0,1\}^k$. The fiber $F_q$ is a face of $K$.
Discard the coordinates identically zero on $F_q$, leaving $r'\le r$
coordinates each positive at some point of $F_q$. Averaging such
points yields $x^*\in F_q$ strictly positive on all $r'$ coordinates;
downward closure puts $[0,x^*]\subseteq F_q$, so $\dim F_q=r'$ and
$F_q$ is an anti-blocking body in $\R^{r'}$ (or a single point $z$ if
$r'=0$, which is illuminated directly in $K$ by the single ambient
direction $w-z$ for any $w\in\intr(K)$). When $r'\ge 1$, by
Theorem~\ref{thm:antiblocking}(1), $F_q$ is illuminated within
$\aff(F_q)$ by at most $2^{r'}\le 2^r$ directions, with equality
$=2^r$ only when $r'=r$ and $F_q=\prod_{i=1}^r[0,l_i(q)]$
($l_i(q)>0$), and any finite relative illuminating list $\{u_m\}$ for
the face $F_q$ tilts to an ambient illuminating list for $F_q$ in $K$:
fix $z\in F_q$ and $w\in\intr(K)$, and replace $u_m$ by
$u_m+\varepsilon(w-z)$. If
$p\in F_q$ has $y=p+tu_m\in\relint(F_q)$, then
\[
  p + t\bigl(u_m+\varepsilon(w-z)\bigr)
  = (1-t\varepsilon)\Bigl(z + \frac{y-z}{1-t\varepsilon}\Bigr) + t\varepsilon w
\]
lies in $\intr(K)$ for all sufficiently small $\varepsilon>0$ (and on
a relative neighborhood of $p$ in $F_q$), because, for fixed $t$, the point
in the large parentheses lies in $\aff(F_q)$, depends continuously on $p$ and
$\varepsilon$, and equals $y\in\relint(F_q)$ for $\varepsilon=0$. Compactness of
$F_q$ yields a single working $\varepsilon>0$.

If some corner fiber $F_q$ can be illuminated in $K$ by at most
$2^r-1$ ambient directions, let $X\subseteq\bd K$ be the compact
subset left unserved by those directions. Then $\pi X\subseteq Q\setminus\{q\}$.
Because every point of $Q\setminus\{q\}$ is served in $Q=[0,1]^k$ by
one of the $2^k-1$ inward sign directions of the remaining corners
$q'\in\{0,1\}^k\setminus\{q\}$, covering $\pi X$ by $2^k-1$ compact
sets $Q_{q'}\subseteq Q\setminus\{q\}$, where the sign direction of $q'$ serves every point
of $Q_{q'}$, and applying
Lemma~\ref{lem:var-lift} with $\mathcal{L}_{q'}=2^{[r]}$ gives
$I(K)\le (2^r-1)+2^r(2^k-1)=2^{k+r}-1$.

Hence $I(K)=2^{k+r}$ forces every corner fiber $F_q$ to be a full
coordinate box $\prod_{i=1}^r[0,l_i(q)]$ ($l_i(q)>0$) whose $2^r$
corners are pairwise \emph{incompatible} in $K$, that is, no direction serves two of
them in $K$. (If one direction served two corners, then $2^r-1$ directions would serve all
vertices of $F_q$, and hence all of $F_q$.) In particular, for each corner $q$ and
index $i\in[r]$, $(q,0)$ and $(q,l_i(q)e_i)$ are incompatible in $K$,
so $\intr(K)-(q,0)$ and $\intr(K)-(q,l_i(q)e_i)$ are disjoint.
Separating them produces an affine function $h(q',x)$ on
$\R^k\times\R^r$ attaining its minimum $0$ on $K$ at $(q,0)$ and its
maximum $l_i(q)$ on $K$ at $(q,l_i(q)e_i)$ (scaled so its $x_i$-coefficient
is $1$). For every $m\ne i$, let $c_m$ be the $x_m$-coefficient of
$h$. Testing $h\ge 0$ at $(q,l_m(q)e_m)\in F_q$ gives $c_m\ge 0$, and
testing $h\le l_i(q)$ at $(q,l_i(q)e_i+l_m(q)e_m)\in F_q$ gives
$c_m\le 0$; hence $c_m=0$. Thus $h(q',x)=x_i+\alpha(q')$ with $\alpha$
affine on $\R^k$, satisfying
\[
  0 \le x_i + \alpha(q') \le l_i(q) \qquad\text{for all }(q',x)\in K.
\]
Evaluating at $(q',0)\in K$ gives $\alpha(q')\ge 0$ for all $q'\in Q$,
so $x_i\le l_i(q)$ throughout $K$. In particular $l_i(q')\le l_i(q)$
for all corners $q,q'\in\{0,1\}^k$, so $l_i(q)=L_i$ is independent of
$q$. Therefore $K\subseteq Q\times\prod_{i=1}^r[0,L_i]$; conversely,
convexity of $K$ containing every corner box
$\{q\}\times\prod_{i=1}^r[0,L_i]$ yields
$K=Q\times\prod_{i=1}^r[0,L_i]$, which is a parallelotope.

\textbf{(3).} Let $P=\{z\in\R^d : n_j\cdot z\le b_j,\ 1\le j\le m\}$
be a $d$-polytope in irredundant facet form ($d\ge 2$), and suppose
deleting one facet inequality, say $n_1\cdot z\le b_1$, leaves an
unbounded polyhedron $P'$. Let $v\ne 0$ be a recession direction of
$P'$, so $n_j\cdot v\le 0$ for all $j\ge 2$. Since $P$ is bounded,
$n_1\cdot v>0$. For every $z\in P$, the ray $z+tv$ ($t\ge 0$)
satisfies $n_j\cdot(z+tv)\le b_j$ for all $j\ge 2$ and meets the
facet $G=P\cap\{n_1\cdot w=b_1\}$ at
$t(z)=(b_1-n_1\cdot z)/(n_1\cdot v)\ge 0$. In affine coordinates
$(q,x)\in\aff(G)\times\R$ where $G$ lies in $\{x=0\}$ and $-v$ is
the $+x$-direction, $P$ projects onto $Q=G$ with every fiber
$F_q=\{x\ge 0 : (q,x)\in P\}$ an interval $[0,h(q)]$ (downward closed
in $\R_{\ge 0}$). Applying~(1) with $r=1$ shows that if the
$(d-1)$-polytope $G$ satisfies the ordinary Hadwiger assertion, then
so does $P$. Hence a least-dimensional polytope counterexample $P$
must remain bounded upon deleting any single facet inequality.

Dually, an irredundant facet system with $n_1\cdot z\le b_1$ deleted
is unbounded if and only if there exists $v\ne 0$ with $n_j\cdot v\le 0$
for all $j\ge 2$ (and necessarily $n_1\cdot v>0$ by boundedness of
$P$), i.e., if and only if for some $v\ne0$ the open linear halfspace
$\{u\in(\R^d)^* : u(v)>0\}$ contains $n_1$ and no other outward facet
normal $n_j$. Since $P$ is bounded, every open linear halfspace contains at least one
outward facet normal. Thus remaining bounded under every single-facet deletion is
equivalent to every open linear halfspace containing at least two
outward facet normals.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{99}\raggedright
\bibitem{AHZ} D. Aiger, S. Har-Peled and G. \v{Z}u\v{z}i\'c, \emph{Hadwiger's covering
conjecture in three dimensions}, arXiv:2611.32334 (2026).
\bibitem{Ba} D. Barg, \emph{The Hadwiger conjecture for unconditional convex bodies}, REU paper, University of Michigan (2016),
\href{https://lsa.umich.edu/content/dam/math-assets/math-document/reu-documents/Barg-paper.pdf}{lsa.umich.edu}
\bibitem{Bo} V. G. Boltyanski, \emph{The problem of illuminating the boundary of a convex body},
Izv. Mold. Fil. Akad. Nauk SSSR (1960), no.~10 (76), 77--84 (in Russian).
\bibitem{BM} V. Boltyanski and H. Martini, \emph{Covering belt bodies by smaller homothetical copies},
Beitr. Algebra Geom. \textbf{42} (2001), no.~2, 313--324.
\bibitem{Da} C. Davis, \emph{Strict illumination from a nearly cubical projection}, research version of
December 14, 2026,
\href{https://itsdavis.com/solved-conjectures/results/illumination-smooth-planar-products/cubical-projections/}{itsdavis.com}
\bibitem{DG} L. Danzer and B. Gr\"unbaum, \emph{\"Uber zwei Probleme
bez\"uglich konvexer K\"orper von P. Erd\H{o}s und von V. L. Klee},
Math. Z. \textbf{79} (1962), 95--99.
\bibitem{T} D. Goel, \emph{Every $d$-dimensional polytope with at most $d+2$ facet directions satisfies
Hadwiger's (1957) illumination conjecture}, version 2, 2026,
\href{https://doi.org/10.5281/zenodo.25733973}{doi:10.5281/zenodo.25733973}
\bibitem{GM} I. Ts. Gohberg and A. S. Markus, \emph{A problem on covering of convex figures by similar figures},
Izv. Mold. Fil. Akad. Nauk SSSR (1960), no.~10 (76), 87--90 (in Russian).
\bibitem{Go} Y. Gorodzha, \emph{Fractional illumination and the optimal exponential rate in
Hadwiger's covering conjecture}, arXiv:2609.23913v1 (2026).
\bibitem{H} H. Hadwiger, \emph{Ungel\"oste Probleme, Nr. 20}, Elem. Math. \textbf{12} (1957), 121.
\bibitem{Iv} I. Ivanov, \emph{Illuminating primitive polytopes}, arXiv:2607.08944v1 (2026).
\bibitem{Ko} S. Korsky, \emph{Illuminating convex bodies with $O(d2^d)$ directions}, Hexagon 2612.07713v1 (2026).
\bibitem{L} F. W. Levi, \emph{\"Uberdeckung eines Eibereiches durch Parallelverschiebung seines offenen Kerns},
Arch. Math. (Basel) \textbf{6} (1955), 369--370.
\bibitem{Pu} A. R. Pullagurla, \emph{Notes on Hadwiger's illumination problem}, preprint, 2026,
\href{https://doi.org/10.5281/zenodo.24829822}{doi:10.5281/zenodo.24829822}
\bibitem{S} A. Schejter, \emph{Illumination of finite boundary sets
and convex bodies with prescribed cube corners}, Hexagon 2612.01032v1 (2026).
\bibitem{Sh} G. C. Shephard, \emph{Polytopes with centrally symmetric faces},
Canad. J. Math. \textbf{19} (1967), 1206--1213.
\bibitem{SV} W. R. Sun and B.-H. Vritsiou, \emph{Illuminating $1$-unconditional convex bodies in $\mathbb{R}^3$ and
$\mathbb{R}^4$, and certain cases in higher dimensions}, Canad. J. Math.,
\href{https://doi.org/10.4153/S0008414X25101260}{doi:10.4153/S0008414X25101260}, arXiv:2407.11331.
\bibitem{W} S. Wu, \emph{Five antipodal points and the illumination
of a three-dimensional convex body}, arXiv:2612.08811v1 (2026).
\end{thebibliography}
\end{document}